\documentclass[11pt,letterpaper]{article}
\usepackage[textwidth=6.43in,top=.82in,bottom=1.23in,
            headheight=14pt,headsep=16pt,footskip=27pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\definecolor{ink}{HTML}{112F46}
\definecolor{accent}{HTML}{006663}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 hypertexnames=false,bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,
 pdftitle={How to Build an Indifferentiable PRU},
 pdfauthor={Joseph Carolan, Aditya Gulati, Dakshita Khurana},
 pdfsubject={A proposed proof of statistical indifferentiability for five and seven in-place permutations with a phased Fourier gate}]{hyperref}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\poly}{\operatorname{poly}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{How to Build an Indifferentiable PRU}
\author{Joseph Carolan \qquad Aditya Gulati \qquad Dakshita Khurana}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \begingroup\centering
    {\fontsize{16}{20}\selectfont\bfseries\@title\par}%
    \vspace{9pt}%
    {\normalsize\@author\par}%
  \endgroup}
\renewcommand*{\l@section}{\@dottedtocline{1}{0em}{2.05em}}
\makeatother

\begin{document}
\maketitle

\begin{abstract}
Can a simulator with access to one Haar unitary answer queries to the
individual permutations in a unitary product?
We propose a proof of statistical indifferentiability for two constructions
of pseudorandom unitaries (PRUs). In both cases we isolate two independent
blocks of three permutations and encode each block as a formal Haar
variable and a private remainder. A reversible change of variables lets
the simulator decode just the block it needs.
The central step is a word algebra that records how internal paths move,
split and merge. It lets the simulator recover an old history coherently,
even when the current pattern of copies hides information about its parent.
\end{abstract}

\section{The joint oracle experiment}\label{sec:model}
Let $N=2^n$ and $m\in\{5,7\}$. Sample independent uniform permutations
$P_1,\ldots,P_m$ of \mbox{$\{0,\ldots,N-1\}$} once and identify them with their
in-place matrices. With the rightmost factor acting first, define
\begin{equation}
 C_m=P_m D P_{m-1} D\cdots D P_1,\qquad
 D_{xy}=N^{-1/2}\exp\!\left(\frac{2\pi i(x^2+4xy+y^2)}{4N}\right)
 \label{eq:gate}
\end{equation}
for $0\le x,y<N$. The same public gate $D$ occurs at every position. A signed query to
$U$ preserves its selector and acts by one of
$U,U^\dagger,U^\top,\bar U,I$ in coherent superposition, with the
phases of the displayed matrices.

\paragraph{Interfaces.}
In the real experiment the direct port answers signed queries to $C_m$
atomically. The primitive port answers signed queries to $P_i$ with
coherent choice of name and mode. The ports share the sampled permutations. In the ideal experiment
the direct port answers atomic signed queries to one Haar unitary
$V\in U(N)$ sampled at the outset.
The simulator $S^V$ answers primitive requests with signed access to
that same $V$. It starts with blank private memory, retains it between
requests and receives no notice of direct calls.

\paragraph{Strategies.}
The strategy $\mathcal D$ may use arbitrary processing and an arbitrary
sample-independent reference. It chooses the next port classically and
adaptively. Each transcript has at most $q_{\rm out}$ direct slots and
$q_{\rm in}$ primitive slots, counting idle slots. Probabilities average
over the samples and the experiment's outcomes.

\begin{theorem}[Joint comparison]\label{thm:main}
For either $m$ and any public polynomial caps $q_{\rm out},q_{\rm in}$, put
\mbox{$p=1+3q_{\rm out}+q_{\rm in}$} and \mbox{$h(d)=2d^2+50d+2$}.
There is a polynomial-time online simulator $S$, chosen as a function
of $n,m$ and the caps before the strategy, such that
\[
 \sup_{\mathcal D}
 \big|\Pr[\mathcal D^{C_m,(P_i)_i}=1]-
       \Pr[\mathcal D^{V,S^V}=1]\big|
 \le \frac{\poly(p)}{\sqrt N}+2^{-n}.
\]
The simulator makes at most $4h(p)q_{\rm in}$ additional signed queries to $V$.
\end{theorem}

\subsection{Proof strategy}
For a product $V=BA$ of independent Haar matrices, a simulator can
keep $A$ and answer $B$ by applying $VA^\dagger$. This works because
the change of variables $(A,B)\mapsto(A,V)$ preserves product Haar
measure. For permutation factors the same formula would generally give
a dense matrix. The proof therefore changes variables only after
encoding each block. The encoding has to work on states already
correlated with individual factors.

\paragraph{Two descriptions of one product.}
Write $C_m=BPA$. In chronological order this is the word
$a\,c\,b=v$, where $c$ denotes the middle permutation $P$.
We can eliminate either $a$ or $b$. The simulator keeps one description
and switches to the other when it needs to decode the opposite block.
The two descriptions use the same ideal sample. Lemma~\ref{lem:expose}
states the local encoding property that makes this possible.

\paragraph{Paths and copies.}
Inside a block, an unbranched path reduces to its starting side and a
signed length $k$. Appending a step changes $k$ by one in the indicated
direction. On $t$ remaining paths, $t+1$ coherent degree readings recover
the changes of all $t$ lengths. Copies require an extra operation.
Two forks joined by a path of length zero fuse, and the resulting fork
can hide whether its parent was uniform. The writer reads one letter
further to recover that distinction. Section~\ref{sec:write} gives the
inverse rule and Appendix~\ref{sec:base} works out a superposition.

\paragraph{Error convention.}
We write $X\simeq Y$ when the norm of $(X-Y)v$ on every unit input in
the stated domain is bounded by a fixed polynomial in the working sizes
times $N^{-1/2}$, uniformly over reference registers. When a hypothesis
allows a test error, its stated contribution is included as well.
We count errors on unnormalized vectors before erasing any control.
The resulting polynomial in Theorem~\ref{thm:main} has fixed, unspecified
degree. The bound is negligible for polynomial caps and concerns the
specific gate in~\eqref{eq:gate}.

\begingroup
\small
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup
\clearpage

\section{Two descriptions of the product}\label{sec:block}
The simulator uses a decomposition $C_m=BPA$ in which $A$ and $B$
depend on independent triples of permutations. For $m=5$, sample two
independent uniform permutations $A',B'$ privately and set $P_3=B'A'$.
Every value of $P_3$ has exactly $N!$ such factorizations, so this
preserves the joint law of all five public names. For $m=7$, condition
first on the middle permutation $P=P_4$. The two decompositions are
\begin{center}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}clcl@{}}
\toprule
$m$ & $A$ & $P$ & $B$ \\ \midrule
5 & $A'DP_2DP_1$ & $I$ & $P_5DP_4DB'$ \\
7 & $DP_3DP_2DP_1$ & $P_4$ & $P_7DP_6DP_5D$\\
\bottomrule
\end{tabular}
\end{center}
Reading a word from left to right in time reverses the order of its
matrix factors. Thus $a\,c\,b=v$ gives the substitutions
\[
 b=c^{-1}a^{-1}v,\qquad a=vb^{-1}c^{-1}.
\]
Composing them recovers the original letter by cancellation. The
conjugate words use the same $c$ because $P$ is real. To implement
these substitutions we first represent the two blocks by formal
Haar variables.

\subsection{The local encoding requirement}
Represent a private random variable $Z$ in $L^2$ of its probability
law. Its initial state, or \emph{vacuum}, is the constant function $1$.
A query multiplies a vector-valued function pointwise by its matrix.
For an acceptance effect $T$, the squared norm after applying $T^{1/2}$
is the average acceptance probability.

The \emph{degree band through $d$} is the span of monomials of total
degree at most $d$ in the matrix entries and their conjugates. For a
triple we sum the degrees over its three permutations. Let $\Pi_e$ be
the orthogonal projection onto the increment at degree $e$, and put
$\Pi_{\le d}=\sum_{e=0}^d\Pi_e$. The polar coordinates in
Appendix~\ref{sec:direct} represent degree by a record count.
A \emph{formal Haar letter} stores coefficients of functions of a Haar
variable. Appendix~\ref{app:technical} implements multiplication on
these coefficients without access to a sample.

\begin{lemma}[Encoding one block]\label{lem:expose}
For each $F\in\{A,B\}$, including its fixed end factor, and each
polynomial working size $b\ge7$, there is a private contraction $J_F$
on the sample band through $b-4$. It maps into a formal Haar letter $G$
of degree at most $h(b)$ and a private remainder. It preserves vacuum
and norm up to the stated error. On inputs of degree at most $d\le b-4$,
its output above formal degree $h(d)$ has norm $\simeq0$. On inputs of
degree at most $b-7$, for every signed mode $\mu$,
\[
                  J_F F^\mu \simeq G^\mu J_F .
\]
A padded unitary $U_F$ implements $J_F$ on the input band with the same
order of error in the full vector norm. Both $U_F$ and its literal
inverse are available without querying the ideal oracle.
\end{lemma}

The lemma applies to the entire band, including coefficients created by
queries to individual permutations. Section~\ref{sec:finish} and
Appendix~\ref{app:outer} prove it. We now derive the simulator assuming
the lemma.

\subsection{One stored state and a reversible change of variables}
Put $K_0=h(p)$ and $b=p+3K_0+10$. Let $v$ be the real state after
any prefix of the interaction. Write $f(L,R)=(J_A\otimes J_B)v$,
suppressing the two private remainders. The simulator uses the
representation
\begin{equation}
   (\Omega v)(L,V)= f(L,V L^\dagger P^\dagger).
   \label{eq:master}
\end{equation}
Here $L$ is formal and $V$ is the actual ideal sample. At fixed $L$,
the change from $R$ to $V=RPL$ preserves Haar measure. Thus $\Omega$
is a near-isometry on the product of the two bands through $p$.
It acts only on private coordinates, so it commutes with public
operations. Its compressed Gram defect is small by the variational
formula for the norm of a Hermitian operator.

\paragraph{Direct calls.}
A real prefix has degree at most $3q_{\rm out}+q_{\rm in}=p-1$ in
each triple. In the forward mode, first work with independent $L,R$.
Moving the encoders through $B,P,A$ in that order by
Lemma~\ref{lem:expose} gives $RPL f$. The two errors add since the
remaining factors are contractions. The change of variables in
\eqref{eq:master} preserves the integrated error and replaces $RPL$
by $V$. Transposition and adjunction reverse the factor order, while
conjugation preserves it. Hence in every mode
\[
             \Omega(BPA)^\mu v \simeq V^\mu \Omega v .
\]
The simulator takes no action during a direct call.

\paragraph{The switch.}
The opposite description keeps $R$ as its formal variable,
\[
        (\Omega'v)(R,V)= f(P^\dagger R^\dagger V,R).
\]
At fixed $V$ the map $g(R)\mapsto g(VL^\dagger P^\dagger)$ switches
from $\Omega'$ to $\Omega$, since
$P^\dagger(VL^\dagger P^\dagger)^\dagger V=L$. This map and its inverse
preserve Haar measure and the degree filtration, hence every orthogonal
degree increment. Define $D_{\rm sw}$ by this unitary through degree
$2K_0$ and by the identity in corresponding padded bases above that cutoff.

To bound the cutoff error, truncate the two independent letters
\emph{before} substitution. For
$f_0=\Pi_{\le K_0}^L\Pi_{\le K_0}^R f$,
Lemma~\ref{lem:expose} gives $\|f-f_0\|\simeq0$.
Both descriptions preserve this norm after integration, as each fixes
one Haar letter and translates the other. At every $V$, substitution
in a monomial of bidegree $(d_L,d_R)$ leaves formal degree at most
$d_L+d_R$. The switch is therefore exact on the two descriptions of
$f_0$, giving
\[
             \|D_{\rm sw}\Omega'v-\Omega v\|\le 2\|f-f_0\|\simeq0 .
\]
The estimate is in joint norm over the original samples.

\paragraph{Gates for the switch.}
The two coefficient banks store entries and their conjugates.
A pair $(x,y)$ in the positive bank represents $R_{yx}$. Expanding
\[
 (VL^\dagger P^\dagger)_{yx}
 =\sum_{j,k}V_{yj}\overline{L_{kj}}\,\overline{P_{xk}}
\]
shows that the switch exchanges the banks and sends the two fields to
$V^\top\ket y$ in the new input and $P^\dagger\ket x$ in the new output.
Conjugate both actions for a negative pair. Appendix~\ref{app:outer}
proves that these rules are exact in polar coordinates.

Route the occupied positions of both banks reversibly into consecutive
slots. Process $2K_0$ slots with idle padding, then exchange the banks
including their lengths. The routing permutes the vacant positions as
well. This uses at most $2K_0$ signed queries each to $V$ and $P$.
Allocate space for $2h(b)$ formal letters and for the intermediate
circuits, with fixed reversible actions on unused encodings.

\subsection{Decoding a single block}
Let $\alpha,\beta$ be the independent permutation triples defining
$A,B$, respectively. We call their original coefficient registers
\emph{native} registers. The two decoding identities are
\begin{align}
 U_A^\dagger\Omega v &\simeq (J_B v)(\alpha,V A(\alpha)^\dagger P^\dagger),
 \label{eq:decodeA}\\
 U_B^\dagger\Omega' v &\simeq (J_A v)(P^\dagger B(\beta)^\dagger V,\beta).
 \label{eq:decodeB}
\end{align}
Each right-hand side keeps one native triple in polar coordinates and
the opposite remainder, with the formal slot blank. Each is a joint
near-isometry by Haar invariance. A native query on the decoded triple
acts by pointwise multiplication.

To prove~\eqref{eq:decodeA}, apply $U_A$ to its right-hand side.
First truncate $J_Bv$ in $R$ through degree $K_0$, obtaining $g_0$.
This costs the norm of the discarded tail. Substituting
$VA^\dagger P^\dagger$ for $R$ rotates at most $K_0$ pairs, each with
one signed $A$ action. A positive pair acquires
$A^\dagger P^\dagger\ket x$ in the input field, with $y$ unchanged.
The negative bank uses the conjugate rotation.

Throughout these rotations the native $\alpha$ degree is at most
$p+3K_0=b-10$. Replace $U_A$ by $J_A$ and commute $J_A$ through
the rotations, replacing $A$ by $L$ one field at a time. Intermediate
arrays need not be symmetric or harmonic, so perform the rotations on
the full ordered arrays. At fixed $\alpha$ the complete rotation
preserves the symmetric harmonic subspace, as does the complete
replacement at fixed $L$. Polar synthesis in $V$ is isometric there.
Extend it by zero on the orthogonal complement to obtain a contraction
$\mathcal S_V$ on the full array.

Write $T(A)$ for the product of the rotations. Synthesis acts on
separate fields from $U_A$. A telescoping sum with contractive suffixes
therefore gives
\[
 \big\| U_A\mathcal S_V T(A)g_0
       -\mathcal S_V T(L)J_Ag_0\big\|
 \le (\epsilon_{\rm circ}+K_0\,\epsilon_{\rm step})\|g_0\|,
\]
where the errors are the circuit and signed step bounds of
Lemma~\ref{lem:expose} through $b-10$. The second vector is the
truncated form of~\eqref{eq:master}. Restoring the two tails costs at
most twice the discarded norm by joint Haar invariance. Unitarity of
$U_A$ proves~\eqref{eq:decodeA}.

For~\eqref{eq:decodeB}, substituting $P^\dagger B^\dagger V$ for $L$
fixes $x$ and sends $y$ to
$(P^\dagger B^\dagger)^\top\ket y=\bar B P\ket y$ on a positive
pair. Conjugate on a negative pair. The same estimate for $\beta$,
with synthesis in the same $V$, gives $\Omega'$. The untruncated
right-hand sides can reach native degree $p+3h(b)$. We allocate this
larger band for storage and use the smaller band $b-10$ in the
intertwining estimate.

\subsection{The online simulator}
The vacuum assertion of Lemma~\ref{lem:expose} supplies the opening
comparison on blank memory. The simulator keeps a common formal register,
separate native memories and the two remainders. Each $U_F$ exchanges
its native layout with the formal register and its own remainder while
fixing the other remainder. The following table lists the gates in
execution order.

\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}ll@{}}
\toprule
Requested factor & Gates in chronological order\\ \midrule
In $A$ & $U_A^\dagger$, native action, $U_A$\\
In $B$ & $D_{\rm sw}^\dagger$, $U_B^\dagger$, native action,
$U_B$, $D_{\rm sw}$\\
$P_4$ when $m=7$ & signed action of $P$\\
\bottomrule
\end{tabular}
\end{center}

For $m=5$, names $1,2$ use $A$ and $4,5$ use $B$. Name $3$ applies
$A'$ then $B'$ in forward and conjugate modes, and $(B')^\dagger$
then $(A')^\dagger$ in adjoint and transpose modes. Pad to three
slots $A,B,A$. For $m=7$, names $1,2,3$ use $A$ and $5,6,7$ use $B$.

The unchanged name
and mode control the entire schedule, with identity in every unused
slot. Each branch thus acts at most once on each triple per primitive
request, and makes at most one round trip through the switch.

Store the last permutation of each triple as its inverse $\rho$.
A forward call uses the reverse grid for $\rho$, and an inverse call
uses the forward grid. Since permutations are real, these rules also
cover the conjugate and transpose modes. Route each switched field to the
query wire and select idle on inactive controls. Even in superposition
over lengths, $2K_0$ slots per direction suffice. Changing the selector
implements the adjoint of a signed call. Retain all physical work.

\subsection{Accumulating the comparison error}
A direct call contributes at most three degrees per triple and a
primitive call contributes at most one, even partway through the
schedule. Thus each native operation enters and leaves a real prefix
of degree at most $p-1$ in each triple. Write $R_A$ for the map on
the right of~\eqref{eq:decodeA}. A native matrix $T$ acting on
$\alpha$ satisfies $R_A Tv=T R_Av$ since $J_B$ acts on the other
sample. Let $X_T$ be its grid implementation from
Lemma~\ref{lem:grid}, with one spare degree above the full native
storage band. Applying the decoding identity twice gives
\[
 U_A X_T U_A^\dagger\Omega v
 \simeq U_A X_T R_Av \simeq U_A R_A Tv \simeq\Omega Tv .
\]
For $B$, use~\eqref{eq:decodeB} in the $\Omega'$ representation between
the two switches. These comparisons include blank work on the comparison
vectors. We telescope along actual real prefixes, leaving physical
unitaries to act on all error components.

For an adaptive classical schedule, purify each measurement and retain
an inaccessible copy of its classical outcome. At each depth the bound
on a direct sum over orthogonal selectors or transcripts is the maximum
of the individual bounds. Pad shorter transcripts with identities.
Counting a direct request as one step and a primitive request as three
gives at most $q_{\rm out}+3q_{\rm in}$ comparisons. Hence the final
ideal vector $w$ and real vector $v$ satisfy $w\simeq\Omega v$.

For an accessible effect $0\le T\le I$, apply the compressed Gram
estimate to $T^{1/2}v$. This is valid because $\Omega$ acts only on
private coordinates. The remaining difference of squared norms is at
most $(\|w\|+\|\Omega v\|)\|w-\Omega v\|$. The total difference in
acceptance probabilities is therefore bounded by the compressed Gram
defect plus $(2+o(1))\|w-\Omega v\|$.

For $m=7$, average over $P$ and replace this sample throughout the
ideal computation by one persistent grid. Conditional on $V$, there
are at most $(4K_0+1)q_{\rm in}$ uses of $P$, including all switches.
Applying Lemma~\ref{lem:grid} along the true sampled prefixes adds
error $\simeq0$. For either construction the two switches together use
at most $4K_0$ calls to $V$ per primitive request. This proves the
reduction to Lemma~\ref{lem:expose}.

\paragraph{Resource counts.}
The degree of a real prefix controls the accuracy required of the
encoder. The switch determines the simulator's query count. In
particular, a direct call increases the degree budget even though the
simulator is inactive. The following bounds use $K_0=h(p)$.

\begin{center}
\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}r@{}}
\toprule
Quantity & Upper bound \\\midrule
Real degree in either triple & $3q_{\rm out}+q_{\rm in}$\\
Formal degree used by a switch & $2K_0$\\
Native degree used to justify decoding & $p+3K_0$\\
Native degree before truncation & $p+3h(b)$\\\midrule
Uses of the middle grid for $m=7$ & $(4K_0+1)q_{\rm in}$\\
Additional signed calls to $V$ for either $m$ & $4K_0q_{\rm in}$\\
\bottomrule
\end{tabular*}
\end{center}

\section{The word algebra of a triple}\label{sec:paths}
Remove the fixed end rotations and orient the last permutation
backwards. The triple then has the form $F=\rho^\dagger D\tau D\pi$.
Each record of an exterior permutation has one field facing the
middle of the triple. We call these fields \emph{data wires} and
assign them type $l$ on the $\pi$ side and $r$ on the $\rho$ side.
The middle variable is a permutation $\tau$ in the sampled model
and a formal Haar matrix $H$ in the target model.

\paragraph{The local problem.}
We seek an encoding that preserves the data registers and replaces
the coefficients of $\tau$ by coefficients of $H$ and private
memory. It must intertwine the following operations and their
adjoints up to the stated error.
\begin{enumerate}
\item Take one signed step on a wire, changing its side.
\item Insert $u=N^{-1/2}\sum_x\ket x$ or copy a basis label
by $J\ket x=\ket{x,x}$.
\item Reorder wires with their types.
\end{enumerate}
Copying is essential when a query hits a known permutation pair.
The answer is already in the record, and the query must return it
while retaining the pair. Appendix~\ref{app:outer} derives the
precise requirement, Definition~\ref{red:wire}, from the four terms
of a marked permutation call. There we write $J_*$ for the copy
map to distinguish it from the triple encoder $J_F$.

\subsection{The two-color writer on a path}
Each internal step has a starting type and a sign. In the table
only, $d_0,d_1,x$ denote $D,\bar D,\tau$, respectively. The sampled
words are written in chronological order.
\[
\begin{array}{c|cc|cc}
 &\multicolumn{2}{c|}{\text{sampled words}}&
   \multicolumn{2}{c}{\text{formal matrices}}\\
 \text{from}&+&-&+&-\\ \hline
 l&d_0 x d_0&d_1 x d_1&H&\bar H\\
 r&d_1^{-1}x^{-1}d_1^{-1}&d_0^{-1}x^{-1}d_0^{-1}&H^\top&H^\dagger
\end{array}
\]
Each step changes type, and adjacent steps of opposite signs
cancel. Thus every nonempty reduced path has constant sign.
Its starting type $s$ and signed length $j$ determine it uniquely.
Write $s_j$ for the ending type, equal to $s$ for even $j$ and to
the opposite type for odd $j$. Denote the path matrix by $U_{s,j}$
in the sampled model and $\widehat U_{s,j}$ in the formal model.
In either model, suppressing hats,
\[
 U_{s_j,k}U_{s,j}=U_{s,j+k},\qquad U_{s,j}^\top=U_{s_j,j}.
\]
Transposition reverses the path and transposes each letter, giving
the second identity. Since the two endpoint operations add signed
lengths, they commute. This normal form applies only to the internal
paths in the table. Arbitrary primitive words interspersed with
public operations lie outside its scope.

\subsection{Endpoints, Bell pairs and copies}
Let $\phi=Ju$ and $\Delta=I-\ket u\bra u$. We test membership in
the ranges of three kinds of columns. The types in each column are
implicit in the final wires and the indicated displacements.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Column & Meaning & Cost\\ \midrule
$R_a=U_a u$ & ray from a uniform root & $|a|$\\
$B_c=(I\otimes U_c)\phi$ & two endpoints of a Bell pair & $|c|$\\
$S_{a,b}=(U_a\otimes U_b)J\Delta$ & two copies of a centered root & $|a|+|b|$\\
\bottomrule
\end{tabular}
\end{center}
Write $P_C=CC^\dagger$ for the range projector of a column $C$.
For $J_f\ket x=\ket x^{\otimes f}$ put
$J[a_1,\ldots,a_f]=(\bigotimes_i U_{a_i})J_f$.
We call the range projector of $J[a,b]$ a \emph{raw equality}.
It has the exact orthogonal decomposition
\begin{equation}
 J[a,b]J[a,b]^\dagger=P_{S_{a,b}}+P_{B_{a+b}}. \label{eq:raw}
\end{equation}
Indeed, transposition gives $J[a,b]u=B_{a+b}$. A Bell pair thus
requires only the sum $a+b$, whereas a fork requires both arm
lengths. For example, the centered part of $J[a,-a]$ costs $2|a|$
and its Bell part costs zero.

\subsection{Analytic estimates for the word operations}
The proof uses three estimates that remain valid when the current
wires are entangled with earlier records.
\begin{enumerate}
\item \textbf{Degree.} Up to the error denoted by $\simeq$, each
column raises degree by its cost and its range projector commutes
with every degree projection. A positive answer has small norm
when the cost exceeds the input degree bound
(Theorem~\ref{thm:base-growth} in Appendix~\ref{sec:base}).
\item \textbf{Pullback.} The tests $P_C$ approximately commute.
A \emph{parallel expansion} $C$ inserts disjoint rays and Bell
pairs and replaces each remaining parent by a group
$J[a_1,\ldots,a_f]$. For each test $P$ the rule
$PC\simeq C b_C(P)$ is the same in both models. Evaluating $b_C(P)$
uses at most two elementary answers, their complements or a
constant (Lemmas~\ref{lem:base-pull} and~\ref{lem:parallel} in
Appendix~\ref{sec:base}).
\item \textbf{Displacement.} For sampled inputs with small overlap
with translated Bell pairs, coherent degree readings recover signed
displacements. A further step changes only the displacement of the
wire it acts on (Lemma~\ref{lem:clock}). The argument in
Appendix~\ref{sec:radius} holds one wire at a fixed destination
while the others move.
\end{enumerate}
We first use degree and pullback to identify the copies in a packet
of wires. We then use displacement to encode the remaining paths.

\section{Parsing the copy history}\label{sec:parse}
Fix the working size $b$, the number of rounds $r=b+3$, the residual
degree cap $d_0=b+2$ and the test window $W=100(h(b+2)+b+10)$.
Each round records one letter of the history, then collapses the
groups identified by that letter.

\paragraph{The scan.}
For a packet of $t$ wires list exactly the compatible $P_R,P_B,P_S$
tests of cost at most $W$, writing each pair in increasing order.
We call the positive outcomes of these three families
\emph{elementary positives}. A payload \emph{avoids} a test if
the projection onto its positive outcome has small norm.
Evaluate the constants, complements and raw equalities of
Appendix~\ref{sec:base} from the recorded bits. In particular
the identity has no bit of its own.
For a raw equality take the XOR of the centered and Bell answers,
substituting zero for each out-of-window bit \emph{separately}.
This keeps the Bell term of $J[a,-a]$ even when $2|a|>W$.
A complement flips the evaluated bit.

The list has $m=O((t+1)^2(W+1)^2)$ candidates. The scan $G$ writes
their answers coherently on fresh bits by applying
\[
           W_i=I+P_i\otimes(X_i-I).
\]
Here $X_i$ flips bit $i$, and $Z_i$ projects that bit onto one.
Moving $P_i$ through the writes, with exact agreement at its own
write, gives
\begin{equation}
               GP_i\simeq Z_iG\simeq P_iG. \label{eq:scanw}
\end{equation}
Indeed, for $j\ne i$ moving $P_i$ through $W_j$ costs at most
$2\|[P_i,P_j]\|$ on the relevant band. At its own fresh bit,
$P_i W_i=W_i P_i=Z_iW_i$ as maps from blank bit $i$. Moving in
either direction thus costs at most $2m$ times the largest commutator
error of Lemma~\ref{lem:base-pull}. The same telescoping argument
commutes a degree cutoff through every scan prefix by
Theorem~\ref{thm:base-growth}. Reserve enough extra degrees for
the full length of each intermediate product, including those used
to take adjoints. To discard positive answers of excessive cost,
use the smaller degree bound at the start of the scan.

\paragraph{A letter of the history.}
An answer string $\lambda$ is a legal letter if the following
conditions hold. Rays and Bell pairs are isolated. Positive
centered edges form disjoint complete graphs, each with a common
parent type and a single consistent displacement at each vertex.
All remaining wires pass through individually. Interpret each
graph by the \emph{raw} expansion $J[a_1,\dots,a_f]$. Let
$C_\lambda$ be the parallel expansion with free roots ordered by
their least child index. Set $C_\lambda=0$ on illegal letters.
One round applies
\[
             A=C^\dagger G,\qquad C=\sum_\lambda
                     \ket\lambda\bra\lambda\otimes C_\lambda .
\]
Counts, types and root order after a letter are functions of the
entering types and that letter. Pad all answer arrays with zeros at
unused indices. Compute the routing controls reversibly and erase
them from the retained letters and the original types. This convention
also applies in the reverse scan.

\begin{lemma}[Parsing]\label{lem:parse}
On inputs of degree at most $d_*<W/4$, we have $CA\simeq G$ and
$AP_i\simeq Z_i A$. A round preserves the upper degree bound to
this accuracy. For $r$ rounds starting with $t\le b+1$ wires,
each pair of consecutive letters $\lambda,\mu$ satisfies
\begin{equation}
             \lambda_i=b_{C_\lambda}(P_i)(\mu)
               \quad\text{for every bit }i \label{eq:compatible}
\end{equation}
except on a component of small norm. Outside that same component,
all positive answers have cost at most $d_*$ and the final two
letters are empty (all zeros). The final payload avoids each
$R,B,S$ test of polynomial working length, including tests chosen
using the retained controls.
\end{lemma}
\begin{proof}
\emph{Legality.}
Fix an input $v$ of norm at most one. Let $w$ be the unnormalized
component of $Gv$ selected by any diagonal condition on the answer
bits. If the condition fixes bit $i$ to $a$, then
$(P_i-a)w\simeq0$ by (\ref{eq:scanw}). If it demands two incompatible
positives, Lemma~\ref{lem:base-pull} gives $w\simeq P_iP_jw\simeq0$.
This covers inconsistent labels and
overlaps with a ray or Bell pair. A positive of cost greater than
$d_*$ has small norm by $Z_iG\simeq GP_i$ and the length bound.

Suppose two positive centered edges agree on the displacement at
their shared vertex. Consider the event that the third edge of the
triangle has a zero centered bit. We may discard the events on which
either original edge costs more than $d_*$. The third edge then
costs at most $2d_*$, so it fits the window. The two raw equalities
$E_1,E_2$ contain their respective centered ranges. Thus
$w\simeq E_1 E_2 w$. Undoing the three vertex rotations identifies
this product with simultaneous ordinary equalities, so $w\simeq E_3 w$.
The Bell part of $E_3$ has small norm on $w$ by its one-position
overlap with the first centered edge. Its centered part is small
by the imposed zero bit. Hence $w\simeq0$. These pair and triangle
conditions force complete graphs with consistent vertex labels,
and the types then give a common parent. A union bound on the
commuting answer events costs only polynomially many errors.

\emph{Collapse.}
For a legal letter, the projector onto the expansion range is the
product of the ray and Bell projectors and the raw equality projectors
of its graphs. These commute exactly, as one sees by undoing the
vertex rotations. Let $H$
be the diagonal legality projection and $D_i$ the raw equality for
a centered bit or $P_i$ for a ray or Bell bit. Since $D_iP_i=P_i$,
\[
 \|(H-CC^\dagger)Gv\|^2
    \le \sum_i\|(I-D_i)Z_iHGv\|^2
    \le \sum_i\|(P_i-Z_i)Gv\|^2 .
\]
Together with the bound on illegal letters, this proves $CA\simeq G$.
Since $C^\dagger$ is controlled by the answer, $AP_i\simeq Z_i A$
holds on any polynomial band.

\emph{Degree.}
In $J[a,b]=S_{a,b}+B_{a+b}\bra u$ both degree shifts are
nonnegative up to the stated error. Factor a larger group into
binary copies, using $J[a,0]$ for each successive child and
$J[a,b']$ for the last pair. Telescoping the adjoints shows that
the collapse preserves the upper cutoff to the same accuracy.
Let $P$ denote the cutoff on the appropriate input or output. If
$\|(I-P)AP\|\le\epsilon$, contractivity gives
$\|(I-P)Av\|\le\epsilon\|v\|+\|(I-P)v\|$.
Thus the tail after $j$ genuine rounds is at most $j\epsilon$.
All estimates hold on the orthogonal sum over retained controls.

\emph{Compatibility and termination.}
Starting from $(P_i-Z_i)CA\simeq0$, pull $P_i$ through $C$ and
cancel the controlled isometry on legal letters. With
$B_i=b_C(P_i)$ controlled by the retained letter, this gives
$(B_i-Z_i)A\simeq0$. Apply the next round and use $AP\simeq Z_P A$
for each elementary term of $B_i$. For a raw
equality write $B_i=P_S+P_B$. Moving its two terms through the
next round gives the sum of their answer projections. On legal
outputs this sum equals XOR, and on illegal outputs the collapse
is zero. Omit out-of-window elementary terms by the upper cutoff.
Consequently the norm of the discrepancy event in
(\ref{eq:compatible}) is small, since the difference of two Boolean
diagonals has absolute value one exactly on disagreement. Later
rounds are contractions and keep both letters. Summing over bits
and rounds gives the compatibility bound.

On compatible histories an empty letter forces the next letter to
be empty, since the corresponding expansion is the identity.
Each nonempty letter removes at least one wire. Thus $r=b+3$
rounds suffice to leave two empty letters. On an empty final letter
the collapse is the identity, so (\ref{eq:scanw}) gives avoidance.
For larger indices use the degree bound. For tests controlled by
earlier letters, take the orthogonal sum over the controls or sum
the squared bounds over the polynomially many candidate indices.
\end{proof}

Write $\mathcal A$ for the full parser. Its total rejected
\emph{amplitude} is small. In one round it is exactly
$\|(I-CC^\dagger)Gv\|$, already estimated in the proof. The squared
losses sum on the accepted prefixes by telescoping squared norms.
No conditioning on a particular answer string is needed.

\section{Encoding the residual paths}\label{sec:pathsleft}
Once the parser has removed all visible copies, the remaining
payload needs to support only translations and reorderings.
We represent these operations by a word $g=(\pi,z)$ in which root
$j$ moves by $z_j$ and ends at position $\pi(j)$. Here $\pi$ denotes
a processing order, independent of the exterior permutation in
Section~\ref{sec:paths}. Write $W_g,\widehat W_g$ for the sampled
and formal actions of $g$, and $ag$ for composition in matrix order
when $a$ acts next. Our aim is to store the sampled payload in root
coordinates and reproduce the word on formal Bell pairs.

\subsection{Reading signed displacements}
For an ordered packet of $t>0$ wires and $x\in\mathbb Z^t$, let
$U_x$ denote joint translation by $x$. At a corner $x=\sigma R$,
where $\sigma\in\{-1,+1\}^t$, translate the wires, read the degree
coherently, subtract $tR$ and undo the translation. The resulting
map retains the shifted degree in a separate register and acts by
\begin{equation}
 \mathcal F_x v=\sum_m\ket m\otimes U_x^\dagger
                       \Pi_{tR+m}U_x v .\label{eq:radius-F}
\end{equation}
Take $R=d_0+16$. Start with all signs positive, then switch them
to negative one at a time in order. This gives $t+1$ readings
$m_0,\ldots,m_t$. Appendix~\ref{sec:radius} proves the following
covariance property.

\begin{lemma}[Degree readings]\label{lem:clock}
Suppose $1\le t\le b+1$, $v$ has degree at most $d\le d_0$,
$\|v\|\le1$, and $\|P_{B_c}^{ij}v\|\le\rho$ for every compatible
pair $i,j$ and $|c|\le2R+4$. A signed step $\delta$ on wire $i$
before the probes is equivalent, up to error
$\poly(b+1)(N^{-1/2}+\rho)$, to applying the step afterwards and
adding $\delta\sigma_i$ to the answer at each corner $\sigma R$.
All radii may also be reduced to $d+16$ to this accuracy.
Both comparisons include the payload and every answer register.
For a step at the cap allow one spare input degree. The bound is
homogeneous in $v$, with $N^{-1/2}$ replaced by $N^{-1/2}\|v\|$
for general $v$.
\end{lemma}

Separate the displacement coordinates from the invariant data by setting
\[
 z_i=\left\lfloor (m_{i-1}-m_i)/2\right\rfloor,\qquad
 e_i=m_{i-1}-m_i-2z_i,\qquad u_0=m_0-\sum_i z_i .
\]
These data determine all the answers. A step $\delta$ on wire $i$
changes $z_i$ by $\delta$ and leaves every other coordinate fixed.
For example, a negative step on the second of three wires changes
the readings by $(-1,-1,+1,+1)$. Only $m_1-m_2$ changes among the
successive differences, and its change is $-2$.

Every $|z_i|$ is at most $R$ on the exact support, since the translation
between adjacent corners acts on just one leg for $2R$ steps and
can change degree by at most $2R$. This support argument applies
to consecutive readings even when earlier readings disturbed the
state. By the smaller-radius assertion,
\begin{equation}
             \sum_i |z_i|\le t(d+16) \label{eq:resdegree}
\end{equation}
apart from the stated vector error. The circuit can therefore use
the fixed radius $R$ without knowing the smaller input bound $d$.

\subsection{Preparing and erasing the word label}
Prepare $\pi$ in uniform superposition and process position $\pi(j)$
in slot $j$. In this order run the probes and translate
each sampled wire by $-z_j$. For data types $\mathbf s$, the resulting
root type $a_j$ is $s_{\pi(j)}$ flipped according to the parity
of $z_j$. Keep the returned wires, their types, the residual count,
the sampled coefficient and $(e,u_0)$ in the private remainder.
Pad unused registers with blanks. The remainder contains no extra
copy of the original data types, processing order or readout.

Prepare a fresh Bell pair for each root, keeping the reference
halves in root order. On data half $j$ apply $\widehat U_{a_j,z_j}$
and send it to $\pi(j)$. The resulting isometry has terms of the form
\begin{equation}
 \ket{T_g}\otimes (W_g^\dagger v_{g,e,u_0})\otimes
        (\widehat W_g\otimes I)\phi^{\otimes t}.
 \label{eq:choi}
\end{equation}
Here $v_{g,e,u_0}$ denotes the corresponding readout component in the
original wire order with its amplitude, including $1/\sqrt{t!}$.
We suppress the invariant bits $e$, the integer $u_0$ and the root
types. The tag $T_g$ is a binary array with ones at
$(\pi(j),j,z_j)$ and displacement range $[-R-2,R+2]$. Use it to
uncompute the order and displacements. Together with the retained
invariants, the tag distinguishes every term before erasure.
Orthogonality therefore gives norm preservation even for entangled
sampled inputs. All formal operations share a single new Haar
coefficient register initialized to vacuum.

For the next operation $a$ we have two exact identities
\[
 W_{ag}^\dagger W_a=W_g^\dagger,\qquad
 (\widehat W_{ag}\otimes I)\phi^{\otimes t}
 =(\widehat W_a\otimes I)(\widehat W_g\otimes I)\phi^{\otimes t}.
\]
Thus the private payload stays fixed and the public wire moves as
required. The tag, however, changes from $T_g$ to $T_{ag}$. We must
erase it coherently.

\begin{lemma}[Direct erasure]\label{lem:erase}
Flip each tag bit once, controlled by the corresponding translated
Bell test in the formal model. In any fixed order the resulting tag
is blank up to $\simeq$. Projecting onto blank defines a contraction
$D_{\rm res}$ with small rejected amplitude. Up to $\simeq$, this
map commutes with reordering and its output data avoid every $R,B,S$
test of polynomial length. These conclusions hold throughout the
input band of degree at most $d_0$ without an avoidance hypothesis.
Under the Bell hypothesis of Lemma~\ref{lem:clock}, it also intertwines
a signed step and satisfies (\ref{eq:resdegree}) as a formal degree
bound, both to error $\poly(b+1)(N^{-1/2}+\rho)$.
\end{lemma}
\begin{proof}
\emph{Testing the tag.}
Let $Q_i$ be the translated Bell test between the data and reference
wires specified by tag position $i$, using the indicated length and
root type. Let $Z_i$ project onto one in the corresponding tag bit.
An incompatible test is zero. By transposition each $Q_i$ is an
ordinary Bell test on this extended set of wires. Its type
controls are the fixed data types and the retained root types.
No test reads a tag bit as a control. If $w$ is the
tagged state then
\[
                         \|(Q_i-Z_i)w\|\simeq0.
\]
Indeed on a tagged term a true match passes exactly. On the same pair
with a wrong compatible length the Bell overlap is small by
Lemma~\ref{lem:base-pull} on formal vacuum. All disjoint Bell
preparations may be performed afterwards because they act by
pointwise unitaries on other wires. On two different pairs the
tested halves have maximally mixed joint marginal, giving norm $1/N$
at each formal sample. The tag and retained invariants are still
present, so the estimates combine in squares.

\emph{Erasing the tag.}
To bound the component in which bit $i$ ends at one, commute its
flip to the beginning. The cost is polynomial times $N^{-1/2}$ by
the pullback lemma on the full intermediate degree bands.
Immediately after this flip, the norm of the component at one is
$\|(Q_i-Z_i)w\|$, since the two terms from old bit zero and one
are in orthogonal ranges of $Q_i$ and $I-Q_i$. No later gate touches
this bit. Sum the squared bounds. This proves erasure without
assuming orthogonality of the terms after deleting the tags.
In detail, with $M_0=t^2(2R+5)$ bits, write $F_i=I+Q_i(X_i-I)$
and $F$ for the ordered product. If the largest initial mismatch
norm is $\alpha$ and each $[Q_i,Q_j]$ costs at most $\beta$ on
the literal intermediate bands, then
\[
 \|(I-\ket0\bra0_{\rm tag})Fw\|
 \le\left(\sum_i\|Z_iFw\|^2\right)^{1/2}
 \le\sqrt{M_0}\big(\alpha+4M_0\beta\|w\|\big).
\]
The individual inequalities use $Z_iF_i=Z_i(I-Q_i)+X_i(I-Z_i)Q_i$.
For commutations, reserve the degree reached by the tagged
preparation plus the sum of the walk lengths of all test circuits.
This bound also covers any reordering.

\emph{Reorderings and steps.}
For a data permutation $\gamma$ take $\pi'=\gamma\pi$. The
processed sequence and private remainder agree exactly and the
first tag index is permuted by $\gamma$. For a step $\delta$ on
data wire $i$, take $j=\pi^{-1}(i)$. By Lemma~\ref{lem:clock}
the answer change gives $z'_j=z_j+\delta$ with all other
displacements, $(e,u_0)$ and the root types unchanged. The returned
sampled vector agrees by cancellation in (\ref{eq:choi}).
The reading errors combine in squares over $\pi$ with weight
$1/t!$. The formal tagged vector transforms by the same step
on wire $i$ and the relabeling
\[
           (i,j',k)\longmapsto(i,j',k+\delta)
                 \qquad\text{for all }j' .
\]
Indeed $\widehat U_{s_i,\delta}\widehat U_{a_{j'},k}
=\widehat U_{a_{j'},k+\delta}$ on compatible indices. This
also conjugates their Bell projectors exactly. Incompatible
indices remain incompatible.

Use padded index sets and extend the relabeling bijectively on
unused coordinates. Any unmatched boundary candidates have zero
bits on all tagged terms in the two preparations since $|z_j|\le R$
before the shift. For each such candidate move its flip first and
omit it at cost at most $2\|Q_iw\|$ plus the commutation errors,
using its own index for $i$. This estimate is on the still
tagged vector. Repeat for each omission, then reconcile the two
remaining orders by at most $M_0^2$ swaps. Projection onto blank
is invariant under the tag permutation. This proves both covariances.

\emph{Avoidance and degree.}
On each tagged term the data are maximally mixed at every fixed
formal sample. A ray projector has rank one on one wire, a Bell
projector has rank one on two wires, and a centered copy projector
has rank $N-1$ on two wires. Each positive component thus has norm
at most $1/\sqrt N$ for a unit input. Commute the corresponding test
through all flips by Lemma~\ref{lem:base-pull}, then through the
blank projection. Finally, each tagged term satisfying
(\ref{eq:resdegree}) uses at most $t(d+16)$ formal steps from
vacuum. Move the degree cutoff
through the flips by Theorem~\ref{thm:base-growth}. This proves
the formal tail claim. For zero wires store the entire sampled
coefficient in the remainder and use formal vacuum.
\end{proof}

\paragraph{The limitation of fixed weights.}
The dependence of the word on the input matters even for a single
wire. Consider a variant of (\ref{eq:choi}) with no tag, with
$v_j=v$ before weighting and sample-independent vector weights
$c_j$ supported on $|j|\le L$, where $\sum_j\|c_j\|^2=1$. Allow
the weights to depend on the starting side. Two positive steps
restore that side. On a unit input the error in moving those steps
through the map has norm
$\|c-S^2c\|_{\ell^2}$, where $S$ shifts the index by one.
Indeed lengths $j$ transform with different Haar scalar phases
$e^{ij\theta}$ and are orthogonal after averaging. Equal lengths
have the same returned sampled vector by cancellation. Extend $c$
by zero. Since $S^{2(L+1)}c$ has disjoint support from $c$,
\[
       \sqrt2\le (L+1)\|c-S^2c\|_{\ell^2}.
\]
Telescoping the two steps shows that some step has error at least
$1/(\sqrt2(L+1))$. For this choice of weights, a polynomial
window cannot give negligible error. In our construction the degree
readings make the word depend coherently on the input.

\section{Reversible updates of the copy history}\label{sec:write}
We now show how to update all the letters of a parsed history
without leaving a copy of the old word. The incoming operation $M$
is a reordering, a signed step, a ray insertion or a raw split
$J[a,b']$. We allow reorderings throughout. Insertions and splits
start with zero displacements. Each update replaces a letter
$\lambda$ by $e=F_M(\lambda)$ and passes a new operation, the
\emph{carry} $M_\lambda$, to the next level. On the histories under
consideration the raw expansions satisfy the exact identity
\begin{equation}
      M C_\lambda=C'_e M_\lambda,\qquad e=F_M(\lambda).
      \label{eq:fork}
\end{equation}
Primes indicate the new types. To compute each bit of $e$, pull
its test through $M$ and read the resulting bits of $\lambda$.

\subsection{Fusion and detachment at a split}
A reordering renames the vertices and passes the induced root order
to the next level. A step adds its sign to a ray length, Bell length
or incident arm displacement. If the wire is a singleton, pass the
step to the next level. An insertion creates an isolated ray.

For a split, call the two new children \emph{twins}. Let $s$ be the
displacement of the old arm being split and let $\mathbf c$ list the
other arm displacements of that group. For a free parent, copying
basis labels gives
\[
 (J[a,b']\otimes I)J[s,\mathbf c]
     =(J[a,b']\otimes J[\mathbf c])J[s,0]
       \qquad(\mathbf c\ne\varnothing).
\]
If $s=0$, the twins fuse with the other children into a single group.
If $s\ne0$, the twins form a group of their own. A lone remaining
child must have label zero as a singleton, so its rotation moves
into the carry. For a Bell pair place the split leg first and use
$B_c=J[0,c]u$. The table gives the seven cases of~\eqref{eq:fork}
up to reordering. Here $I$ leaves the other roots unchanged,
and $q$ counts the other arms in $\mathbf c$.

\begin{center}\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}ll@{}}
\toprule
Old component & New component & Carry\\ \midrule
Singleton & $J[a,b']$ & $I$\\
$J[0,\mathbf c]$, $q\ge1$ & $J[a,b',\mathbf c]$ & $I$\\
$J[s,c]$, $s\ne0$ & $J[a,b']\otimes I$ & $J[s,c]$\\
$J[s,\mathbf c]$, $s\ne0$, $q\ge2$ & $J[a,b']\otimes J[\mathbf c]$ & $J[s,0]$\\
\midrule
$R_0$ & $B_{a+b'}$ & $I$\\
$R_s$, $s\ne0$ & $J[a,b']$ & Insert $R_s$\\
$B_c$ & $J[a,b',c]$ & Insert $R_0$\\
\bottomrule
\end{tabular*}
\end{center}

To check
that the scan selects the prescribed groups, observe that the
matching twin Bell test pulls back to $R_0$ and the matching centered
bit to its complement. Any possible external edge
from a twin requires the matching arm and pulls back to the raw
equality with label $(0,c)$. By (\ref{eq:raw}) this reads the old
centered edge or the old Bell. All other incidences vanish by
Lemma~\ref{lem:parallel}. Unaffected groups are retained.

\paragraph{Why look ahead by one letter?}
An old Bell pair $J[0,c]u$ and a centered pair $J[0,c]f$ with
$f\perp u$ both produce the same three-child group on splitting
the first position. Testing just the group misses the difference.
After collapsing the group its root is $u$ or $f$. The next letter
contains precisely the $R_0$ test that distinguishes them.

\subsection{Recovering a letter from two consecutive letters}
Let $e,e_2$ be consecutive new letters. When $e$ certifies
membership in the range of $M$, set
\[
      K_e=M^\dagger C'_e,\qquad MK_e=C'_e,\qquad
      L_M(e,e_2)_i=b_{K_e}(P_i)(e_2).
\]
For insertion, $e$ must contain the inserted ray. For a split it
must contain either the matching centered edge or the Bell pair
with the matching sum. On legal letters these conditions ensure
that the entire range of $C'_e$ lies in the image of $M$.

The map $K_e$ is again a parallel expansion. It deletes the inserted
ray, undoes a step or permutation, or merges twins. A matching Bell
pair becomes an inserted $u$. In a copy group replace the twins by
one arm of displacement zero and retain every other arm with its displacement. This is a
through wire only if the twins were the entire group. For an inverse
step on a singleton allow a translated through wire. Use fixed
defaults on unused controls.

\begin{lemma}[Writing and recovery]\label{lem:bit}
Use the degree bands and carries checked below and retain all earlier
controls. Set $T=A'_2 A'_1 M$ using the first two new rounds.
If $\operatorname{copy}_L$ appends the predicted old letter, then
\[
        \operatorname{copy}_L T
          \ \simeq\ T G
          \ \simeq\ A'_2\,\operatorname{carry}_F A .
\]
In the middle expression $G$ records the old letter and leaves the
payload uncollapsed. In the last expression
$\operatorname{carry}_F$ keeps the old letter, appends
$F_M(\lambda)$ and applies $M_\lambda$ to the collapsed payload
before the second new round.
\end{lemma}
\begin{proof}
Fix one old projector $P_i$. Set $Q_i=MP_iM^\dagger$.
For a new test $P'_j$ use pullback through $M$ to get
\[
 P'_jQ_i\simeq M b_M(P'_j)P_iM^\dagger
         \simeq M P_i b_M(P'_j)M^\dagger
         \simeq Q_iP'_j.
\]
Thus $G'Q_i\simeq Q_iG'$. Keep all adjusted labels in this calculation
even outside the scan window. The range $MM^\dagger$ is identity,
an inserted ray test, or the raw equality of the twins. By
(\ref{eq:scanw}) and (\ref{eq:raw}) the new scan on the image of
$M$ records this range up to small error. Legal tags on that range
allow the stated $K_e$. On these controls,
\[
 \begin{aligned}
 A'_1 M P_i
 &= C'^\dagger G' Q_i M\\
 &\simeq C'^\dagger Q_i C' A'_1 M
   = K^\dagger P_i K A'_1 M
   \simeq b_K(P_i) A'_1 M .
 \end{aligned}
\]
The replacement uses $G'M\simeq C'A'_1M$ on the entering band.
Here $K$ is controlled by $e$. On retained controls
$K_e^\dagger K_e=I$. On discarded controls both $A'_1Mv$ and
$A'_1MP_i v$ have small norm by the range estimate. For the second
input commute the degree cutoff through $P_i$ first. Apply $A'_2$
and read the predicted bit by the scan estimate. Writing $Z_{L_i}$
for the projector onto a predicted one gives
\[
                     T P_i\simeq Z_{L_i}T .
\]
This is the inverse rule on a coherent state. Move the writes of $G$
through $T$ one at a time, starting with the last. For a write with
an arbitrary target bit the cost is at most twice the error in
$TP_i\simeq Z_{L_i}T$ on the entering
band, plus twice the norm of any tail on its actual old scan prefix.
Those tails are small by degree commutation. The predicted flips
act on separate old bits with common new controls. Their product
appends $L$ from the new tags, proving the first comparison.

For the second, $P'_j M G\simeq M b_M(P'_j)G$ predicts bit $j$
from the retained old letter by (\ref{eq:scanw}). Telescope the new
writes against the predictions, whose prefixes touch only tag bits.
Thus $G'MG$ may be replaced by appending $F_M$ to $MG$.
Now replace $G$ by $CA$ and use (\ref{eq:fork}) to cancel the new
collapse. Apply $A'_2$. After decomposing raw equalities, any
omitted elementary term has small norm on the entering band.
The predictions commute with retained controls.
\end{proof}

\paragraph{Window check.}
Use $d_*=h(b)+2$ for the original payload in this comparison.
On genuine prefixes old labels have absolute value at most $d_*$
up to small norm. Every carried arm is either a current old arm or
zero, with a possible unit step. It is bounded by $d_*+1$ independently
of the depth. Thus the changed degree is at most $3d_*+2$ and the
range tests of $M$ and every predicted positive fit the window.
Since $3d_*+2<W/4$, the parsing estimates apply even after a
prefix of $G$. We may omit invalid old letters at a cost bounded
by the norm of their component. All constants are uniform in the
retained letters.

\subsection{Updating the entire history}
Take initial and final packet sizes at most $b+1$ and initial
degree at most $h(b)+2$. Use the top operations of displacement
zero for insertion and splitting. The following reversible
computation defines a writer $\mathcal W_M$.
\begin{enumerate}
\item Keeping the old word, write the new word into blanks by
iterating $F$ and computing the next operation by (\ref{eq:fork}).
\item Apply the terminal operation to the residual packet.
Uncompute temporary controls from the retained old word.
\item Recover the old word successively from neighboring new letters
using $L$, appending one empty letter as look-ahead. XOR the result
into the old word and undo the recovery arithmetic.
\end{enumerate}
Use reversible XOR on padded strings and fix defaults on all
unused controls. The terminal operation on valid histories is a
reordering with at most one signed step. Indeed, an empty old
letter absorbs a split on a singleton or a ray insertion, and the
last two old letters are empty. On unsupported controls set the
terminal gate to the identity, padding for the ordering. The writer
serves as a comparison map. The physical encoder uses the sampled
parser and the adjoint of the formal parser.

The purpose of the last step is to remove the old record while
preserving superpositions of different histories. An exact update of
the raw expansions in~\eqref{eq:fork} would by itself only describe
what happens on a given letter. We must compare two maps on the entire
input band. One parses the original input and updates the result.
The other applies $M$ first, then runs the new parser from the start.
In both models the required identity is
\begin{equation}
        \mathcal W_M\mathcal A\simeq
                        \ket{0}_{\rm old}\mathcal A'M .
        \label{eq:writer}
\end{equation}
Here $\mathcal A'$ denotes the full parser on the new packet. The blank
register on the right includes all the old letters. This is the form
needed in Section~\ref{sec:finish}, where the two parsers act on
different coefficient spaces but use the same rule for updating
letters.

\subsection{Comparing consecutive histories}
To prove~\eqref{eq:writer}, compare the two sides before the final
XOR. For $1\le j\le r+1$, define a contraction $H_j$ that outputs
both words and one extra new letter.
\begin{enumerate}
\item Run $j-1$ genuine old rounds. From these letters compute the
first $j-1$ new letters by $F$ and the operation carried into round $j$.
\item Apply that operation and run the actual new rounds $j,\ldots,r+1$.
\item Starting with the carry into round $j$, predict old letters
$j,\ldots,r$ by $L$ on consecutive new letters. Update the carry
after each prediction from the predicted old letter. These predictions
are reversible computations into blank bits with temporary work erased.
\end{enumerate}
With padded counts and fixed defaults, these maps are contractions
even on mismatched strings.

\paragraph{The common suffix.}
Fix the retained prefix through round $j-1$. The two procedures
differ in how they produce the old letter $j$ and the new letters
$j,j+1$. In the notation of Lemma~\ref{lem:bit}, with the incoming
carry playing the role of $M$, the comparison is
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\toprule
Map & Local operation & Source of old letter $j$\\\midrule
$H_j$ & $\operatorname{copy}_L T$ & Predicted from new letters $j,j+1$\\
$H_{j+1}$ & $A'_2\operatorname{carry}_F A$ & Read by the old parser\\
\bottomrule
\end{tabular}
\end{center}
Both procedures leave the same registers for the suffix. In particular,
the next prediction uses the carry computed from the old letter $j$
now present, whichever procedure wrote it. All later rounds and
predictions therefore form one common contraction.

\paragraph{Accumulated error.}
Lemma~\ref{lem:bit} bounds the local difference on the direct sum over
genuine old prefixes. Omitting illegal or excessive-cost components
at this step costs at most twice their norm. On a unit input $v$ the
triangle inequality gives
\[
 \|H_1v-H_{r+1}v\|\le
       \sum_{j=1}^r\|H_jv-H_{j+1}v\|\simeq0 .
\]
The sum has one term per round, independently of the number of
possible histories.

\paragraph{The last letter.}
In $H_1$ the extra new round writes an empty letter up to small
error by terminal avoidance. In $H_{r+1}$ it does so after at most
a step and a reordering. Pulling back a single positive then only
relabels it, with indices just beyond the window handled by degree.
For either comparison one can telescope the extra scan against
writing all zeros and use the identity collapse on the empty letter.
With this extra bit string replaced by zeros, $H_1$ has the old word
predicted from the new one, while $H_{r+1}$ has the retained old
word. The same final XOR on both gives (\ref{eq:writer}).

\section{From sampled words to formal words}\label{sec:finish}
The encoder parses the sampled word, transfers the residual paths
and runs the formal parser backwards. With hats denoting the formal
model, define
\begin{equation}
 Y=D_{\rm res}\Pi_{\le d_0}\mathcal A,\qquad
 E=\widehat{\mathcal A}^{\dagger}Y.
 \label{eq:encoder}
\end{equation}
The residual map $D_{\rm res}$ preserves all history tags, and
the projector checks the degree using a failure flag. The key issue
is whether the resulting vector lies close enough to the range of
the formal parser. Any component orthogonal to that range is lost
when we apply the adjoint.

\begin{lemma}[Reverse parsing]\label{lem:reverse}
On $t$ wires and inputs of degree at most $d$ with $t+d\le b$, the
rejected amplitude of $E$ and the norm of its output above formal
degree $h(t+d)$ are both $\simeq0$. Moreover,
$\widehat{\mathcal A}E\simeq Y$.
\end{lemma}
\begin{proof}
\emph{Control of the residual payload.}
Lemma~\ref{lem:parse} bounds the rejected amplitude of both the
forward parser and the final degree check. For the sharper tail
estimate, restrict the input to direct erasure to degree at most
$d$. The norm of the discarded component is small by the same
lemma, so the terminal Bell tests still have small norm.

To see how these errors combine over histories, let $v_\xi$ be
the unnormalized sampled payload for each retained history $\xi$.
Let $P_{\xi,i}$ run through the candidate Bell tests, padded by zero,
and write $\rho_\xi=\max_i\|P_{\xi,i}v_\xi\|$. Apply the normalized
bound of Lemma~\ref{lem:clock} and multiply by $\|v_\xi\|$, ignoring
zero inputs. The resulting norm on the direct sum is bounded by
\[
  \poly(b+1)\left(N^{-1/2}\|v\|
       +\left(\sum_i\sum_\xi\|P_{\xi,i}v_\xi\|^2\right)^{1/2}\right),
\]
because $\sum_\xi\rho_\xi^2\le\sum_i\sum_\xi\|P_{\xi,i}v_\xi\|^2$.
For each $i$ the inner sum is a single squared controlled test norm.
Only polynomially many positions and displacements occur. For any
extra displacements beyond the window use the degree bound. This
argument also allows the terminal step to depend on the history.

\emph{Degree along the reverse computation.}
Restrict $Yv$ once to histories with legal, compatible letters,
positive costs at most $d$, two empty final letters and terminal
formal degree at most $t(d+16)$. By Lemmas~\ref{lem:parse}
and~\ref{lem:erase} and (\ref{eq:resdegree}), this changes the
output on a unit input by $\simeq0$. Tag restrictions commute with
terminal tests. Commuting the degree restriction through those tests
preserves terminal avoidance to the same accuracy.

We claim that at every reverse prefix with $j$ wires the degree
is at most $t(d+16)+2jd$, up to the stated error. A group of
size $f\ge2$ adds at most $fd\le2(f-1)d$ to the degree. Inserted
rays and Bell pairs also cost at most $2d$ per restored wire.
Let $D_j$ project onto degrees through $t(d+16)+2jd$. When undoing
a letter takes the number of wires from $k$ to $j$, we have
$(I-D_j)\widehat C_\lambda D_k=0$ on each permitted control.
The value of $j$ after expansion depends only on
the earlier letters. Thus $D_j$ commutes to the required accuracy
through the inverse writes and their blank check, even when the
current letter is erased. The next tail is bounded by the previous
tail plus the commutator error. In particular no cut is physically
inserted between successive adjoints in the argument below. At the end,
\[
                  t(d+16)+2td\le h(t+d).
\]

\emph{Erasing each letter.}
Write $f$ for the payload immediately before the expansion of
$\lambda$. Except at the terminal round, $f$ is exactly
$\widehat A_{\rm next}^\dagger g$, where $g$ still contains the next
tag $\mu$. On the controls for the preceding tags and $\lambda$,
\[
\begin{aligned}
  (\widehat P_i-\lambda_i)\widehat C_\lambda f
    &\simeq\widehat C_\lambda
          (b_{\widehat C_\lambda}(\widehat P_i)-\lambda_i)f\\
    &\simeq\widehat C_\lambda\widehat A_{\rm next}^\dagger
              (b_{C_\lambda}(P_i)(\mu)-\lambda_i)g=0 .
\end{aligned}
\]
The second line uses the adjoint of $AP\simeq Z_P A$, valid on
any polynomial band by enlarging the dual input by the literal
length. In detail, against an adjoint input of degree at most $D$,
the output can only pair with a dual vector through $D$ plus the
bandwidth of the two forward expressions. This is polynomial even
for the entire literal reverse prefix. The scan estimate
$AP\simeq Z_P A$ needs no legality assumption on that enlarged
band. Use the identity separately on the two summands of a raw
equality. Their bit sum agrees with XOR on legal letters. For an
absent elementary index use the upper degree bound on $f$ before
applying the identity. The last equality is the compatibility
condition (\ref{eq:compatible}). At the terminal round use avoidance.

This argument uses the actual adjoint prefix and allows errors in
erasing the next tag. To bound each nonblank bit of the inverse
scan, commute its flip to the beginning as in direct erasure.
The norm is bounded by the displayed mismatch plus the
commutation errors. Sum over bits and rounds, using the orthogonal
first-failure sectors of a padded implementation. This bounds the
rejected amplitude on the restricted vector. Adding back the
discarded vector costs just its norm, since the rejected amplitude
for a contraction $T$ is the seminorm
$\|(I-T^\dagger T)^{1/2}x\|$.

\emph{Total loss.}
For any contraction $T$, write
$\ell_T(x)^2=\|x\|^2-\|Tx\|^2$. Positivity and telescoping give
$\|(I-T^\dagger T)x\|\le\ell_T(x)$ and
$\ell_{ST}(x)^2=\ell_T(x)^2+\ell_S(Tx)^2$.
Use the latter on the three parts of (\ref{eq:encoder}) and the
former on $T=\widehat{\mathcal A}^\dagger$ at $Yv$. This proves
all assertions. In particular, on the input band the compressed
Gram defect is bounded by the square of the maximum rejected
amplitude on unit vectors.
\end{proof}

\subsection{Intertwining the register operations}
For an insertion, split, signed step or reordering, the letter update
and the arithmetic erasing the old word are identical in both
models. The terminal carry passes through $D_{\rm res}$ by
Lemma~\ref{lem:erase}. On the genuine terminal band the input degree
is at most $d$ and after the carry at most $d+1<d_0$.
Suppressing the common blank and the length check, we have
\[
\begin{aligned}
 \widehat{\mathcal A}' E' M
   &\simeq D_{\rm res}\mathcal A'M
    \simeq D_{\rm res}\mathcal W_M\mathcal A \\
   &\simeq\widehat{\mathcal W}_M D_{\rm res}\mathcal A
    \simeq\widehat{\mathcal W}_M\widehat{\mathcal A}E
    \simeq\widehat{\mathcal A}'\widehat M E .
\end{aligned}
\]
Lemma~\ref{lem:reverse} gives the first and fourth estimates,
and (\ref{eq:writer}) gives the second and fifth. For the third,
compare the maps before the common XOR, retaining the old controls.
On the predicted new letters, the new terminal types control
$D_{\rm res}$. All information stored by the residual map is in
root order or invariant under the terminal operation. The degree
check can be restored before each residual map at the vector cost
of the entering tail, since the carry adds at most one degree on
legal histories. Apply
$\widehat{\mathcal A}'{}^\dagger$ and use the small forward rejected
amplitude on both inputs, through degree $h(b)+1$ apart from the
proved tails. This uses $\|(I-T^\dagger T)x\|\le\ell_T(x)$
with $T=\widehat{\mathcal A}'$ separately on the two inputs. Thus
$E'M\simeq\widehat M E$ whenever $t+d\le b-1$.

For a removal or merge let $M$ be the corresponding forward
isometry and $P=MM^\dagger$. The recorded ray bit or the two bits
in (\ref{eq:raw}) determine this zero-cost range projector.
Reading these bits before and after (\ref{eq:encoder}) gives
\[
 \widehat{\mathcal A}'\widehat P E'\simeq Z_P Y'\simeq
 Y'P\simeq\widehat{\mathcal A}'E'P .
\]
Cancel the formal parser as above. On every input, including the
orthogonal complement of the inserted space,
\[
       \widehat M^\dagger E'\simeq
       \widehat M^\dagger E'MM^\dagger\simeq EM^\dagger .
\]
Here the first comparison uses $\widehat M^\dagger\widehat P
=\widehat M^\dagger$ and $\widehat P E'\simeq E'P$. The second
uses the forward comparison on $M^\dagger v$, whose degree does
not increase. The vacuum gives only empty tags and uses the
zero-wire residual rule. Finally, truncate the mathematical map at
formal degree $h(b)$ at a cost bounded by the norm of the tail.
The same circuit works for every smaller band.

\subsection{Circuit implementation and total error}\label{sec:loss}
Compute graph components, check legality and order their roots by
reversible polynomial operations. A range test undoes the relevant
walks, tests a uniform vector, a Bell pair or equality and restores
the walks. For a centered positive subtract the commuting Bell
component of raw equality. Keep comparison bits only long enough
to write the answer and undo their computation. Collapse by undoing
the expansion with all other outputs checked blank. Allocate fresh
work for each round, the residual block and each reverse round. All
orderings and integer labels use polynomial storage. Literal polynomial
bands cover every signed step including those in adjoints.

A forward round has a clean output when the letter is legal and
the excess wires are blank after the inverse expansion. Flag illegal
controls in an orthogonal register. Running this padded unitary
backwards with fresh blank work realizes the adjoint contraction as
its clean block, with the old answer bits now required to be blank.
For the residual operation, flag a failed length check and bypass
the remaining preparation on that branch. Otherwise run the tagged
preparation and the flips and require a blank tag. Keep
failure registers in the circuit without conditioning on success.
All coefficient-space rotations use the same register for a given
sample. A degree readout copies only the length, so it preserves the
polar image. For an inverse sequence, take the prefixes of the
inverse circuit itself, including all entangled work. Their degrees
are bounded by the entering degree plus the full number of signed
steps.

For clean contractions $T_j$ and exact successful prefixes
$x_j=T_jx_{j-1}$, compare the entire physical block $U_j$ to a
unitary realization of the ideal block on padded $x_{j-1}$. Its
vector error $\epsilon_j$ is bounded by telescoping the elementary
signed gates on exact prefixes, using Lemmas~\ref{lem:grid}
and~\ref{lem:formal-circuit}. All other operations preserve the
coordinate representation. Include every failed output in this
comparison, also for an inverse block with fresh work. Consequently
\[
 \|U_s\cdots U_1(x_0,0)-(x_s,0)\|
 \le\sum_j\epsilon_j+\sum_j\ell_{T_j}(x_{j-1})
 \le\sum_j\epsilon_j+\sqrt s\,\ell_{T_s\cdots T_1}(x_0).
\]
Lemma~\ref{lem:reverse} bounds the last amplitude directly, so the
error remains of order $N^{-1/2}$ times a polynomial. The comparison
uses the actual unitary suffixes even on failed branches.

\subsection{Cost and accuracy of the simulator}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
The construction satisfies Definition~\ref{red:wire}. By
Appendix~\ref{app:outer} this implies Lemma~\ref{lem:expose}.
All working sizes are polynomial
in $p$. Scan errors are summed over bits and bounded tuples of bits,
and each change of letter costs one comparison on an actual prefix.
The auxiliary estimates in the appendices have fixed polynomial
loss. The simulator analysis of Section~\ref{sec:block} thus gives a
fixed polynomial times $1/\sqrt N$ uniformly for all strategies.

For clarity, take $B=b+10$. There are $O(B^2)$ displacement
values per arm, $O(B^6)$ candidate bits per round and $O(B)$
rounds. A bit uses $O(B^2)$ signed factors including its inverse
rotations. A parallel expansion uses $O(B^3)$ of them, and
all probes and residual flips use $O(B^4)$ in total. Variable
lengths can use controlled idle padding. Thus $O(B^9)$ signed
factors suffice per parser or inverse parser, even counting all
tests. Take a spare degree $\Lambda=C_0 B^{12}$, for a sufficiently
large absolute $C_0$. It covers the entering bands, the literal
circuits and the duality arguments, including extra tests,
one additional round and the two sides of a commutator. Native
storage $p+3h(b)$ with spare degrees fits as well. These degree
bounds are independent of the order of the retained controls.

The primitive comparisons in the appendices hold for
$N>16(\Lambda+4)^2$ with a fixed polynomial in $\Lambda$
multiplying $N^{-1/2}$. Within a walk the only noncontractive
append products are bounded by $\exp(O(\Lambda^2/N))$.
Each scan requires polynomially many commutations. The history
comparison sums errors on actual prefixes and advances by one
letter in each term. Thus errors accumulate additively across
levels. The remaining composition
through the exterior lists, the two blocks and the oracle schedule
has a fixed number of such polynomial factors. Since $b=O(p^2)$,
the resulting numerator is a fixed polynomial in $p$.

Use reversible integer arithmetic and prefix completion counts for
uniform preparations, including ranks of permutations and multisets.
Synthesize full controlled gates and their inverses, preserving
relative phases, to $2^{-\Theta(n^2)}$ precision per elementary
operation. This contributes at most $2^{-n}$ for sufficiently large
$n$ for fixed polynomial caps. If $N\le16(\Lambda+4)^2$, an
identity simulator suffices. Increasing the polynomial numerator
by $4(\Lambda+4)$ then absorbs the trivial bound of one.
\end{proof}

\appendix

\section{Coefficient spaces for permutations and Haar unitaries}
\label{sec:direct}
We derive both query comparisons directly from the sampled matrices.
In each case we use the complex Hilbert space $L^2$ of the sample
with its probability measure. The initial state is the constant
function $1$, and a query acts by pointwise matrix multiplication.
Applying the square root of a public measurement effect and taking
the squared norm thus gives the outcome probability averaged over
the sample. Public operations commute with every private linear
change of coordinates. All estimates hold after tensoring with an
arbitrary identity.

Throughout this appendix $t$ is a polynomial cap, and $O_t$ absorbs
fixed polynomial factors in $t+1$. We reserve a constant number of
degrees beyond $t$ and take $N$ sufficiently large relative to these
degrees. In particular we may take $N>16(t+4)^2$ here.

\subsection{Harmonic coordinates for permutations}

Index the orthonormal basis of $\mathcal D_d$ by unordered partial
bijections $I$ with $d$ pairs. Normalized orbit sums identify this
space with the symmetric tensors of $d$ pairs having distinct inputs
and distinct outputs. Extend the coefficients by zero on forbidden
tuples. The harmonic projection $Q_d$ selects the tensors for which
the sum over any one input or output field vanishes when all other
fields are fixed. For a uniform permutation $\pi$, define the
completion map by
\[
 L_d\ket I=\sqrt{(N)_d}\,{\bf1}_{I\subset\pi},
 \qquad (N)_d=N(N-1)\cdots(N-d+1).
\]
\begin{lemma}[Harmonic completion]\label{lem:completion}
The image of $\operatorname{ran} Q_d$ under $L_d$ is orthogonal to lower degrees and
$\|(L_d^\dagger L_d-I)Q_d\|=O_t(N^{-1})$.
The polar isometry $U_d$ of $L_d$ restricted to that subspace
maps onto the degree-$d$ increment of the span of the completion
functions.
\end{lemma}
\begin{proof}
The orthogonal complement of the harmonic subspace is spanned by
sums over extensions in one field. For instance, fix $d-1$ edges
and a new image $y$. On a permutation completing the fixed edges,
exactly one unused domain maps to $y$. The summed completion is
therefore a constant times the completion of the $d-1$ edges.
This also applies to the sum over images and to symmetrized slots.

To prove orthogonality and estimate the Gram matrix, take the inner
product of a harmonic completion with the completion of $J$, where
$|J|\le d$. Group compatible $I$ by their exact intersection
$S=I\cap J$ and put $h=d-|S|$. Each of the remaining edges of $I$
avoids every domain and image of $J$. With the slots ordered, use
the zero-sum condition in each of these $2h$ fields to replace its
sum outside the corresponding labels of $J$ by the negative sum
inside. The signs cancel. Distinctness forces the result to vanish
if $|J|<d$. If $|J|=d$, the $h$ edges now sum over all bijections
of the remaining $h$ domains and images of $J$.
The $h!$ orderings of each bijection cancel the divisor $h!$
introduced by ordering the edges.
In particular the replacement can recreate edges of $J$ that were
absent from the original intersection. For $Q_d v=v$ we obtain
\[
 (L_d^\dagger L_d v)_J
   =\sum_{S\subseteq J}\frac{1}{(N-d)_{d-|S|}}
        \sum_{T} v_{S\cup T},
\]
where $T$ ranges over all bijections between the domains and images
of $J\setminus S$. The coefficient comes from the original union of
$d+h$ edges. At $h=0$ this gives $v_J$. At fixed $h>0$ the matrix on
the right is symmetric since $S$ can be used in either direction.
Its row sum is $\binom dh h!/(N-d)_h$. Summing the geometric bound
$(d/(N-2d))^h$ proves the norm estimate with the output unrestricted.
The polar part is then an isometry on the harmonic subspace. Its
image is the full increment because the complementary coefficients
give lower degrees. Here degree through $d$ is indeed the span of the
completions of size at most $d$, since a monomial of permutation
entries is zero or the indicator of a partial bijection.
\end{proof}

\paragraph{Distance to the harmonic subspace.}
The following spectral gap lets us control the cost of projecting
an arbitrary coefficient vector onto the harmonic subspace.
On an ordered distinct tuple, let $F_i$ average position $i$ over all
remaining labels. The gap of $\sum_i F_i$ off its kernel is at least
$1-(d-1)/(N-d+1)$. Indeed, fixing all other positions, the two ranges
for $i\ne j$ have overlap matrix
$(\mathbf1\mathbf1^\top-I)/(N-d+1)$. The common line gives a positive
anticommutator and the remaining principal overlaps are at most
$1/(N-d+1)$. On those ranges use $2ab\le a^2+b^2$ to bound the
anticommutator below by $-(F_i+F_j)/(N-d+1)$. Squaring the sum proves
the gap. The input and output sums commute, and their total preserves
symmetry. Thus the squared distance to the harmonic subspace is bounded
by twice the total uniform-test probability for sufficiently large $N$.

\begin{lemma}[A circuit for a sampled permutation]\label{lem:grid}
There is a coherent unitary circuit $X$ with one bounded list of
pairs such that for the forward direction
\[
 \|X U^\dagger\psi-U^\dagger P\psi\|=O_t(N^{-1/2})\|\psi\|,
 \qquad U=\bigoplus_d U_d ,
\]
on functions of degree at most $t$, where $P$ multiplies by the sampled
permutation. The reverse direction uses $X^\dagger$ and the same bound.
The completed circuit runs in polynomial time to negligible synthesis
error. If the query misses the recorded domain and is perpendicular
to the uniform fresh input, $X$ inserts it and prepares the normalized
uniform superposition of fresh outputs, copied into the record.
\end{lemma}
\begin{proof}
We first construct a unitary between two descriptions of a marked
pair. We then compare each description with the corresponding
restriction of the sampled permutation.

\paragraph{Input and output charts.}
For a forward query with value $x$, remove the pair $(x,y)$ if
present and denote the residual list by $J$. At fixed $J$ there
are two types of input. A fresh input has list $J$ and an unused
domain $x$. A recorded input has the same query $x$ and the list
$J\cup\{(x,y)\}$, with both labels unused in $J$. The possible
marked pairs form a square grid.

The input chart sends each fresh input to the uniform superposition
of marked pairs $(x,y)$ over unused $y$. For recorded inputs it
moves the uniform $y$ direction to a separate sector and retains
its orthogonal complement on the grid. This extra sector balances
the dimensions and makes the chart unitary. The output chart
instead marks the pair by $y$ and uses the uniform $x$ direction.
Identify the grids pointwise, match the extra sectors by rank of
the unused labels, and invert the output chart.

Explicitly, put $m=N-|J|$ and choose bases on each set of unused
labels with index zero in the uniform direction. Denote the $m$
fresh basis vectors by $F_i$ and the $m^2$ grid vectors by $G_{ih}$.
Primes denote the output basis. In both grids the domain index
comes first. The circuit acts as follows.
\[
 \begin{array}{ll}
 F_0\mapsto F'_0,&F_i\mapsto G'_{i0}\ (i>0),\\
 G_{0h}\mapsto F'_h\ (h>0),&G_{ih}\mapsto G'_{ih}\ (i,h>0),\\
 G_{i0}\mapsto G'_{0i}\ (i\ge0).&
 \end{array}
\]
The adjoint follows by reversing these assignments. At the list cutoff $t+2$ the residual
chart with no room for an edge pairs the two fresh lists by rank
only. It is never reached within the horizon. Rank conversion and
sorting use reversible operations on polynomial lists. The uniform
basis change is a preparation taking index zero to uniform over
$[m]$. Use rotations along binary prefixes with squared amplitudes
given by completion counts divided by the parent count. Apply a rotation
only when the remaining suffix is zero and both children exist.
Both indices in each rotation then lie below $m$. Inverting this
preparation decodes the uniform state. Counts use
$O(n)$ bits and polynomial bit precision makes total synthesis error
negligible, for example $O_t(2^{-n})$.

\paragraph{Restriction to a marked pair.} The exact input
chart takes $f_x(\pi)$ to its restriction at $\pi(x)=y$, divided by
$\sqrt N$, with the other $N-1$ labels uniformly permuted. This is an
isometry in the direct sum over $x,y$. The output chart reads the same
restriction after a forward call. For a harmonic $v_x$ at degree $d$,
$U_d v_x$ differs from $L_d v_x$ by $O_t(1/N)$ in norm for unit input.
Write the coefficients as an old part containing input $x$ and a
fresh part omitting it. The old contribution to the exact chart is
\[
 L_{d-1}^{N-1}\big(v_x(J\cup\{(x,y)\})\big)_{J}.
\]
The residual coefficient is harmonic. At $d=0$ this contribution
is absent. The old part has zero component in the extra sector by
the zero-sum condition over $y$. The fresh contribution is
\[
 L_d^{N-1} w_{xy},\qquad
 w_{xy}(J)=\frac{v_x(J)}{\sqrt{N-d}}
 \quad(x\notin\operatorname{Dom}J,\ y\notin\operatorname{Img}J).
\]
These are exactly the coefficients produced by marking a fresh input.
Superscript $N-1$ denotes the conditional problem.

\paragraph{Controlling the lower degrees.}
The full Gram column in Lemma~\ref{lem:completion} controls the
lower-degree part of the fresh contribution without requiring any
bound on the unrestricted completion map. Write $v=(v_x)_x$ for
the unit input in coefficient coordinates.
In the original sample space the old component alone has squared norm
$\|v_{\rm old}\|^2+O_t(1/N)$ by its residual harmonicity. Its inner
product with $L_d v$ is also $\|v_{\rm old}\|^2+O_t(1/N)$ by
Lemma~\ref{lem:completion}.
Hence the entire fresh component has squared norm
$\|v_{\rm fresh}\|^2+O_t(1/N)$. Meanwhile
$\sum_{xy}\|w_{xy}\|^2=\|v_{\rm fresh}\|^2$. The residual harmonic
projection of the $w_{xy}$ loses at most $O_t(1/N)$ in squared norm.
Indeed each one-field zero sum is missing just the deleted label
$x$ or $y$. In ordered coordinates its squared uniform test divides
the squared missing coefficient by $N-d$. For fixed $x,y$ the missing
slice has norm at most $\|v_x\|/\sqrt{N-d}$ before this test.
Summing over $y,x$ and the $2d$ tests and using the gap proves the
claim. Thus the degree-$d$ part alone already has the stated full
fresh squared norm up to $O_t(1/N)$ by Lemma~\ref{lem:completion}.
Pythagoras bounds the lower part by $O_t(N^{-1/2})$ in norm.

\paragraph{Comparison on the full degree band.}
We now compare the two charts in residual polar coordinates. We
will bound the total error, including nonharmonic components, by
$O_t(N^{-1/2})$. Let $R_x,R_y$ denote the
two exact restriction maps, and $T_x,T_y$ the input and output
unitary charts into the same marked grid plus extra sector.
Let $W=\bigoplus_{x,y}(U^{N-1})^\dagger$ embed the conditional
coefficients into the grid with zero extra sector. For the fresh
part, writing $Q$ for the residual harmonic projection, compare
$W L_d^{N-1}w$ with the pure degree-$d$ grid vector $w$.
The error has three contributions, namely the lower-degree part
just bounded, the polar normalization on $Qw$, and $(I-Q)w$. The old part needs only the
polar normalization. Thus $T_xU^\dagger-WR_x$ has norm
$O(\sqrt{(d+1)/N})$ on the $d$th increment. Here the Gram error is
$O((d+1)/N)$ and the squared residual projection loss is at most
$4dN/(N-d)^2$ by the gap. Cauchy--Schwarz over the increments gives
$O((t+1)/\sqrt N)$ on the whole band. The estimate with $x,y$
interchanged holds through $t+1$ using the same padded charts.
Since $R_y P=R_x$ and $X=T_y^\dagger T_x$,
\[
 \|XU^\dagger\psi-U^\dagger P\psi\|
 \le \|(T_xU^\dagger-WR_x)\psi\|
     +\|(T_yU^\dagger-WR_y)P\psi\|.
\]
This proves the comparison. Interchange the two charts for
the adjoint, using $R_x P^\dagger=R_y$.
\end{proof}

For several independent permutation names, use one list per name
and take the tensor product of the private polar changes. Each
controlled term acts trivially on the other lists. Telescoping with
unitary suffixes gives $O_t(N^{-1/2})$ vector error for polynomially many slots,
including repeated adaptive use, with no limit on the public workspace.

\subsection{Harmonic coordinates for Haar unitaries}

For the Haar matrix $V$, use two symmetric banks of pairs. The first
bank records entries of $V$ and the second their conjugates. Write
$\ell,r$ for their sizes and $k=\ell+r$ for the total degree.
Denote the input and output fields by $X_i,Y_i$. In ordered coordinates
let $\Omega$ sum the projectors $\Phi=\ket\phi\bra\phi$,
$\phi=N^{-1/2}\sum_x\ket{x,x}$, on every opposite-bank pair of input
fields and every such pair of output fields. In this subsection
$H$ projects onto the kernel of $\Omega$. Each sum preserves
symmetry. As in the uniform tests above,
the gap off the kernel is at least $1-O_t(1/N)$, since different
overlapping Bell projectors have product norm $1/N$ and disjoint
ones commute. Define the synthesis on ordered pair tensors by
\[
 \mathcal L_{\ell r}\ket{(x_i,y_i)_{i=1}^k}
 =\sqrt{\frac{N^k}{\ell!r!}}\,
    \prod_{i\le\ell} V_{y_i x_i}
    \prod_{i>\ell}\overline{V_{y_i x_i}} .
\]
Restriction to the two symmetric banks includes the normalized
multiplicities, even for repeated labels.

\begin{lemma}[Haar multiplication]\label{lem:haar}
On the harmonic subspace the synthesis maps have mutually
orthogonal images for distinct bidegrees, and each has Gram matrix $I+O_t(1/N)$ in operator norm.
The images of their polar isometries $\mathcal U$ span the
polynomial filtration.
In the polar coordinates, a physical forward query is
\[
 M=H(C_0+B_0^\dagger)H+O_t(1/N).
\]
Here $C_0$ appends to the first bank by transferring the query
register $Q$ into the input
field, creating $\phi$ on the output and $Q$, and multiplying the
symmetric projection by $\sqrt{\ell+1}$. The map $B_0$ appends to the
second bank with fields reversed and factor $\sqrt{r+1}$.
\end{lemma}
\begin{proof}
We first compute the inner products of the synthesis maps. The
resulting Gram estimate lets us pass from multiplication of
polynomials to the action on normalized coefficients.

\paragraph{Haar moments.}
For $p\le N$ the average of
$V^{\otimes p}\otimes\overline V^{\otimes p}$ projects orthogonally
onto the span of normalized pairing tensors indexed by permutations
of $p$ letters. Indeed the average is the invariant projection.
On identifying tensors with operators, invariance means commuting
with every $V^{\otimes p}$. Differentiating along skew-Hermitian
generators and taking complex linear combinations gives commutation
with the infinitesimal action of every matrix, hence with tensor powers
of all invertible matrices by polar decomposition, and with all matrices
by continuity. Diagonal phases force the image of
$\ket{1,\ldots,p}$ to be a combination of its permutations. Applying
tensor powers of arbitrary matrices transfers that
formula to every tensor of basis vectors. Thus the commutant is spanned
by slot permutations, which give exactly the asserted pairings.

\paragraph{Orthogonality and normalization.}
The Gram matrix of the normalized pairings has entries $N^{-d(\sigma,\tau)}$
where $d$ is $p$ minus the number of cycles of the relative permutation.
There are at most $p^{2j}$ permutations at distance $j$ by factoring
into transpositions. A geometric series thus bounds the difference between
the inverse Gram matrix and the identity by $O_t(1/N)$ in maximum
absolute row and column sums. To expand the orthogonal projection, multiply the matrix of
pairing columns on the right by the inverse Gram matrix and then by
the adjoint of the pairing matrix. Unbalanced moments vanish
by scalar phases. In a Gram matrix between two harmonic vectors,
a pairing joining opposite colors inside either vector vanishes
by the kernel restriction. Therefore all input and output pairings
must run between the two vectors. This requires equal bidegrees.
In equal bidegree the factors of $N$ cancel, leaving permutations of
input and output fields of norm one with coefficient $1/(\ell!r!)$
times the inverse Gram entries. There are $\ell!r!$ admissible first
pairings. The identity part of the inverse Gram pairs whole slots,
giving identity on the symmetric domain, and the row bound gives
the error. Finally the orthogonal complement of $H$ is spanned by
symmetrized insertions of opposite-bank Bell pairs on one field.
Their polynomials contract by unitarity to lower degree. This proves
the span assertion.

\paragraph{Raising and lowering degree.}
Multiplication raises total degree by at most one and the same
holds for the adjoint. Orthogonality and the scalar phase therefore
allow only $(\ell+1,r)$ and $(\ell,r-1)$. On synthesis coordinates,
multiplying by $V$ is exactly appending via $C_0$, with the normalizers
as displayed. Projecting to top degree keeps $HC_0H$.
Specifically let $G$ and $G_+$ be the compressed synthesis Grams
on the source and raised harmonic bidegrees. The exact raised block
in polar coordinates is
$G_+^{1/2}HC_0HG^{-1/2}$ since synthesis on the complementary
coefficients has lower degree. Each Gram power differs from the
identity by $O_t(1/N)$ and the append norm is at most
$\sqrt{\ell+1}$. Use the same calculation for inverse multiplication
and take the adjoint of its raised block from $(\ell,r-1)$ to obtain
the other block. At $r=0$ this block is absent. Complex conjugation
of the sampled matrix exchanges the two banks and transpose exchanges
the two fields in every pair. Both preserve Haar measure and the
harmonic condition, hence intertwine the corresponding Grams.
Conjugating the formula by these coefficient permutations gives
the other signed operations.
\end{proof}

\paragraph{Norms of the append maps.}
Let $L$ and $R_{\rm bank}$ index the slots of the first and second
banks. Expanding the append and its adjoint gives
\begin{equation}
 B_0 B_0^\dagger=\sum_{i\in R_{\rm bank}}\Phi_{Q,X_i},\quad
 C_0 C_0^\dagger=\sum_{i\in L}\Phi_{Q,Y_i},\quad
 C_0^\dagger C_0=I+O_t(1/N),\quad
 B_0^\dagger B_0=I+O_t(1/N).
 \label{eq:rawcaps}
\end{equation}
Removal sums over the old slots. When removal follows an append,
the new slot contributes the identity and each other slot contributes
a swap divided by
$N$. For example on the first symmetric bank the resulting operator
is $I+N^{-1}\sum_{i\in L}\mathrm{Swap}_{Q,X_i}$.
The Bell contraction against slot $i$ copies its old output into
the new output and leaves its old input in the query. The sum
preserves the symmetric subspace. In particular an append $Z_0$
using all labels in a single symmetric database also has norm
$1+O_t(1/N)$.

More quantitatively, if all degrees are at most $K+1$,
the row sum away from the diagonal used above is bounded by
$\sum_{j\ge1}((K+1)^2/N)^j=O((K+1)^2/N)$.
In a bank of length $k$ the raw append has squared norm at
most $1+k/N$ by the swap formula. The polar changes in the
raising and lowering blocks therefore cost $O((K+1)^2/N)$.
For a fixed shift different count pairs have orthogonal target
bidegrees, so the same estimate holds on the full band by
adding the two shift errors.
We will use these estimates directly in polar coordinates.

\section{One marked pair for an in-place permutation}
\label{sec:rail-grid}

The circuit of Lemma~\ref{lem:grid} admits a four-term description
in the harmonic permutation coordinates of Appendix~\ref{sec:direct}.
A query can preserve the uniform direction, insert a pair, delete
a pair, or update a marked pair at fixed degree. The last term
accounts for queries that encounter a recorded value. We give the
formula with arbitrary spectator registers so that it can be used
for local comparisons inside a larger state.

Use full symmetric arrays of pairs $(x,y)$ with $x$ the forward
domain field and $y$ the image field. Let $L$ project onto the
basis lists with all inputs distinct and all outputs distinct.
Write $\mathcal H$ for the harmonic projector on this valid space,
requiring zero sum in each individual field after extension by
zero to invalid tuples. Work through polynomial degree $t$ with
spare slots at the top. Put
\[
       u=N^{-1/2}\sum_x\ket x,\qquad P^u=\ket u\bra u,\qquad
       \Delta=I-P^u,\qquad
       \phi=N^{-1/2}\sum_z\ket{z,z}.
\]

On a symmetric tensor of degree $d$ in ordered coordinates,
let $\partial$ single out the last pair and multiply by $\sqrt d$.
Its output consists of the residual symmetric tensor and the
distinguished pair. It vanishes on degree zero. In normalized
occupation bases this sums over possible removed pairs, with
coefficient the square root of the corresponding multiplicity.
In particular all these coefficients are one on valid lists.
The adjoint inserts a distinguished pair by scaled symmetrization.
The map $J_x$ removes the public query $Q$ when it matches the
distinguished input and annihilates the other basis states. Thus
\[
       J_x\ket{q,x,y}={\bf1}_{q=x}\ket{x,y}
\]
and $J_y$ acts analogously at the output. In particular
$J_y^\dagger$ copies the output into the query. Define
\[
 Z_x\ket q=(\Delta\ket q)_x\,\phi_{yQ},
 \qquad
 Z_y\ket q=(\Delta\ket q)_y\,\phi_{xQ}.
\]
These maps act trivially on the residual list and on all other
names. We order tensor factors according to their register labels.

\begin{lemma}[Marked permutation multiplication]\label{lem:rail-grid}
In the above coordinates, on harmonic inputs of degree at most $t$,
forward multiplication by a sampled permutation equals
\begin{equation}
  L\left(P^u_Q+\partial^\dagger Z_x
             + Z_y^\dagger\partial
             + \partial^\dagger J_y^\dagger
               (\Delta_x\otimes\Delta_y)J_x\partial\right)L
   + O\left(\frac{\operatorname{poly}(t+1)}{\sqrt N}\right)
   \label{eq:rail-four}
\end{equation}
in operator norm. The adjoint formula on harmonic inputs interchanges
$x$ and $y$. All four terms, including their cuts, are contractions
up to $\operatorname{poly}(t+1)/\sqrt N$ in norm. Even without
cuts, on unrestricted symmetric arrays the individual norms are
at most $1,\sqrt{t+1},\sqrt t,t$, respectively. For the last term
with cuts the bound is exactly one.
\end{lemma}

\begin{proof}
We express the two charts of Lemma~\ref{lem:grid} as a block matrix
and compare its four blocks with the terms in \eqref{eq:rail-four}.

\paragraph{The marked grid.}
Remove the hit pair if present and fix the residual list $J$. The input
chart has fresh states $F_x$ consisting of $J$ and query $x$, and
grid states $G_{xy}$ consisting of $J\cup\{(x,y)\}$ and query $x$.
Here $x,y$ run over the sets $X,Y$ of unused domains and images of
$J$. The fresh output states have query $y$, and the grid outputs
have the same distinguished pair and query $y$. All chart basis
changes are isometries since the hit is unique. In particular
$J_x\partial L$ is the hit part of the input chart, and
$J_y\partial L$ the hit part of the output chart. This proves
the exact bound for the fourth term. The uncut bounds follow from
the norm $\sqrt d$ of $\partial$ on degree $d$.

Let $u_X,u_Y$ be the uniform unit vectors on $X,Y$ and let
$\Delta_X,\Delta_Y$ denote their complementary projections in the
unused spaces. In the unitary chart of Lemma~\ref{lem:grid},
discard the action on grid inputs uniform in $y$. Ordering the
fresh sector before the grid sector gives the contraction
\begin{equation}
       Y_J=
       \begin{pmatrix}
          \ket{u_Y}\bra{u_X} & \bra{u_X}\otimes\Delta_Y\\
          \Delta_X\otimes\ket{u_Y} & \Delta_X\otimes\Delta_Y
       \end{pmatrix}.
       \label{eq:rail-marked}
\end{equation}
The discarded term vanishes exactly on a harmonic input by the
zero sum over $y$ at fixed $x,J$ and query. The reverse formula
uses the adjoint grid, discarding the grid input uniform over $x$.
Consequently the comparison of Lemma~\ref{lem:grid} applies to this
contraction and its reverse in their respective orientations.

\paragraph{The uniform term.}
We compare the four blocks on the full space of valid inputs.
In the fresh-to-fresh block the full uniform query operator,
restricted to fresh input and output, has the additional
factor $(N-|J|)/N$. Its other entries cost
$O(\sqrt{t/N})$ in norm. Indeed for a fixed input list $I$,
the restriction of $\bra u$ to the hit queries is a row of
norm $\sqrt{|I|/N}$, even on an entangled input. The restriction
of its output $\ket u$ to hit queries in the reverse direction
has the same norm. Different lists are orthogonal because
this term does not change the list. Thus the first term of
\eqref{eq:rail-four} suffices.

\paragraph{Insertion and deletion.}
On a fresh input, $L\partial^\dagger Z_x L$ lands in the grid
sector because $Q$ equals the newly inserted $y$. The unique marked
record recovers the residual list and the choice of pair. The cut restricts $y$ to $Y$, and the
new $x$ to $X$. The resulting grid block is
\[
 \left(I_X-\frac{N-|J|}{N}\ket{u_X}\bra{u_X}\right)
                \otimes\sqrt{(N-|J|)/N}\,\ket{u_Y}.
\]
It differs from the lower left block of \eqref{eq:rail-marked}
by $O(t/N)$. For a hit input to this same insertion formula the
unprojected transfer $\ket q_x$ is rejected by the domain cut.
Only $-P^u\ket q$ remains, and on the hit subspace at fixed list
the norm of $P^u$ is at most $\sqrt{t/N}$. Symmetrization increases
this bound by at most a factor of $\sqrt{t+1}$. This proves the
insertion comparison on the full valid space. Apply it with
fields exchanged from each length $d-1$ to $d$, then take the
adjoint to get the deletion comparison from $d$ to $d-1$.
This adjoint step uses the estimate on the full valid space.
An insertion estimate on harmonic sources alone would only
control the harmonic projection of the deletion output.

\paragraph{The marked term.}
In the grid-to-grid block of \eqref{eq:rail-four}, each complementary
projection is restricted at input and output to its unused set.
As in the previous calculation, the difference from the lower
right block of \eqref{eq:rail-marked} is $O(t/N)$. The bounds
on fixed residual lists combine in orthogonal chart sectors,
and all grid blocks are contractions. This proves all assertions.
\end{proof}

\section{Estimates for the phased Fourier transform}\label{sec:gate}
Take $n\ge1$ and write $e(z)=\exp(2\pi i z)$ and
$u=N^{-1/2}\sum_{x=0}^{N-1}\ket x$. The gate in \eqref{eq:gate}
is the unitary $Q F_N Q$, where $(F_N)_{xy}=e(xy/N)/\sqrt N$
and $Q_{xx}=e(x^2/(4N))$. Reversible squaring into $2n$ bits
followed by binary phase rotations and uncomputation implements
$Q$. Expanding $xy/N$ in binary gives the Hadamard and controlled
phase circuit for $F_N$ with bit reversal. The total cost is
polynomial in $n$ and the desired number of bits of precision.

\paragraph{Entrywise bounds for turns and endpoint rotations.}
Completing the square in the middle index $z$ gives
\[
 x^2+4xz+2z^2+4zy+y^2
     =2(z+x+y)^2-(x^2+4xy+y^2).
\]
The sequence $e(z^2/(2N))$ has period $N$. For every odd $c$,
$g_c=N^{-1/2}\sum_{z<N}e(cz^2/(2N))$ has modulus one.
Indeed, in its squared norm the sum over $z$ at difference $h$
is proportional to $\sum_z e(chz/N)$, zero unless $h=0$ modulo $N$.
Consequently
\[
 D^\top=D,\qquad D^2=g_1\bar D,\qquad D^3=g_1 I,\qquad
             |\tr((D^2)^2)|=|\tr D|=|g_3|=1 .
\]
Also $|\tr D^2|=|\tr \bar D|=1$. The end rotations are
$D,D^\top$ and their conjugates. A turn continuing in the
same direction uses $D^\top D$ or $DD^\top$ and their
conjugates. A reversal cancels. Thus every end rotation and
noncanceling turn $G$ in Appendices~\ref{sec:base} and~\ref{sec:radius}
equals $D$ or $\bar D$ up to a phase. Writing $\circ$ for the
entrywise product, we obtain
\[
 \|G\|_{\max}=N^{-1/2},\quad
 G\circ\bar G=uu^\dagger,\quad \|G\circ G\|=\sqrt{2/N}.
\]
The last identity follows by stripping the row and column phases.
The remaining matrix has entries $e(\pm2xy/N)/N$. Each row has
squared norm $1/N$, with an identical partner at distance $N/2$ and
all other rows orthogonal.

\paragraph{Uniform directions.}
The two remaining estimates are
$\|Gu\|_\infty=O(1/\sqrt N)$ and $|u^\dagger Gu|=O(1/\sqrt N)$,
also for $G^\dagger$. We first derive bounds with a logarithmic loss by completing
quadratic sums. We then remove that loss to retain the stated
estimate even for constant query caps.
For $M=4N$ and dimension $d=1,2$, the relevant quadratic forms have
integer matrices $[1]$ and $\left(\begin{smallmatrix}1&2\\2&1\end{smallmatrix}\right)$.
Both matrices have odd determinant. Every complete quadratic sum modulo $M$,
including arbitrary linear terms, has squared modulus at most
$2^d M^d$ by differencing. Only differences in the kernel of twice
the matrix survive. The normalized Fourier coefficients of the
interval $[0,N)$ have absolute sum $O(\log M)$, by the geometric-series
bound $O(\min(1,1/|k|))$ on centered frequencies. Completing each
interval therefore gives the desired estimates with at most
$O(\log^2 N)$ extra.

\paragraph{Removing the logarithms.}
For a real quadratic $q$ on $[0,1]$ with $|q'|,|q''|\le2$, one has
\[
 \sum_{j=0}^{N-1}e(Nq(j/N))=
 N\sum_{|k|\le3}\int_0^1 e(N(q(x)-kx))\,dx+O(1).
\]
To see this, average the symmetric partial Fourier sums of the
periodized function over the $N$ grid points. At zero the discrepancy with the
average of the two endpoint limits costs at most one in the sum.
For completeness, convergence to the average follows by writing the
Dirichlet kernel as $\sin((2m+1)\pi x)/\sin(\pi x)$, folding the
integral about zero and subtracting the two one-sided limits. The
remaining quotient is piecewise smooth and its sine integral tends
to zero by integration by parts. Only frequencies divisible by $N$
survive grid averaging. For $|k|>3$ integrate by parts once. The
endpoint terms for $k,-k$ sum to $O(1/(Nk^2))$, since the numerator
at the endpoints is independent of $k$. The integral remainder has
the same bound. This proves the formula uniformly in the coefficients.

Apply this successively to the restrictions of
$q(x,y)=(x^2+4xy+y^2)/4$, holding one variable fixed for a row sum.
Each first partial derivative is bounded by $3/2$ and each pure
second partial by $1/2$. In two dimensions the first replacement
costs $O(1)$ at each of the $N$ values of the other variable.
The second costs $O(1)$ uniformly under each of seven integrals
with prefactor $N$. Thus the double sum equals
\[
 N^2\sum_{|a|,|b|\le3}
 \int_{[0,1]^2} e\big(N(q(x,y)-ax-by)\big)\,dx\,dy+O(N).
\]
The one-dimensional remainder is $O(1)$. For each of the finitely
many remaining frequencies we bound the integral by $O(N^{-1/2})$
in one dimension and $O(N^{-1})$ in two dimensions.
For the one-dimensional bound complete the square and rescale by
$\sqrt N$. The primitive of $e(x^2/4)$ is bounded by integration by
parts outside $[-1,1]$.

In two dimensions translate to the unique stationary point and
rescale both coordinates by $\sqrt N$. It suffices to bound the
integral of $e(q)$ over every axis-parallel rectangle. The Hessian has
eigenvalues $3/2,-1/2$, so $|\nabla q|$ is comparable to the
distance from the origin. The part inside the unit disk contributes
a bounded amount. Outside it put $F=\nabla q/|\nabla q|^2$, so that
$|\partial^j F|=O(|x|^{-1-j})$ for $j=0,1,2$ in vector notation.
Apply the divergence theorem to $F e(q)$.
On the circle the boundary contribution is bounded. On each straight
edge the phase has quadratic coefficient $1/4$, so the oscillatory
primitive has a uniform bound by the one-dimensional argument.
The amplitude $F$ has bounded supremum and variation since the
line integral of $|x|^{-2}$ outside the disk is uniformly bounded.
The remaining integral has amplitude $\operatorname{div}F$.
Apply the theorem again with vector field $F\operatorname{div}F$.
Its boundary integral is absolutely bounded by the line integral
of $O(|x|^{-3})$ and its divergence by the area integral of
$O(|x|^{-4})$. Both are bounded. This proves the rectangle estimate.
The original row and double sums are therefore $O(\sqrt N)$ and
$O(N)$, respectively.
Dividing by $N$ and $N^{3/2}$ proves the uniform estimates.

\section{A unitary circuit for formal Haar multiplication}\label{app:technical}
Our circuit uses the fresh exits of the signed path recorder of
Gulati, Khurana and Tomer~\cite{gkt} and the harmonic comparison
of~\cite{note}. We give the circuit and its error analysis on the
entire harmonic band, including the work port. The Haar matrix
$H$ in this appendix is a formal variable. Updating its banks
requires no query to $V$.

\begin{lemma}[Physical multiplication]\label{lem:formal-circuit}
On polar inputs of degree at most $K-2$, a padded polynomial-time
unitary with blank work implements pointwise multiplication by a
signed Haar matrix in coefficient coordinates, with full vector
error $O((K+1)/\sqrt N)$ before synthesis. Its literal inverse
has the corresponding estimate for the reverse multiplication.
The estimate holds with arbitrary references and coherent signs.
\end{lemma}
\begin{proof}
Choose a capacity $K$ with at least two spare degrees above the
largest degree reached at any step of the computation.
Take $16(K+4)^2<N$, as holds
eventually for each polynomial cap. In particular the pairing Gram
series in Appendix~\ref{sec:direct} has ratio at most $1/16$,
and its inverse and polar estimates have absolute constants.

\paragraph{Raw and restricted append maps.}
We first work on symmetric banks without imposing harmonicity.
For a signed operation $g$, write $C$ for
its raw append and $D_-$ for the inverse operation's raw append,
as in Lemma~\ref{lem:haar}. For $H,H^\top$ append to the positive
bank and for $\bar H,H^\dagger$ to the negative one. The entering
field is the input for $H,\bar H$ and the output for $H^\top,H^\dagger$.
A normalized Bell pair connects the other field to the live output.
Write $P$ for the projection onto harmonic banks and put
$\beta=(K+1)/\sqrt N$.

Let $A$ be the append with its exit chosen in uniform superposition
among labels absent from the exit field of \emph{both} banks. Append
the pair and return this exit to the live register. Define $B$
by the inverse signed convention, which exchanges bank and field.
These maps use normalized occupation states. Set them equal to zero
at the top cutoff. For $N>K$ each is an isometry on its interior
domain, because the live label identifies the unique appended pair.
On interior inputs,
\[
 \|C-A\|,\ \|D_- -B\|\le O(\beta),\qquad
 \|C^\dagger C-I\|,\ \|D_-^\dagger D_- -I\|\le K/N .
\]
The second pair of estimates follows by expanding the append and
removal as in \eqref{eq:rawcaps}. For the first pair of estimates,
consider the terms in which the Bell pair selects an occupied exit.
Before symmetrization, these terms have
squared norm at most $K/N$, even with the input correlated with
the old records. Symmetrization costs at most $\sqrt{K+1}$.
On the fresh terms the distinct placements of the new pair are
orthogonal for a given exit, so the symmetrizer with its append
factor gives a normalized occupation state. If $m$ exits were
occupied, the normalization change is $1-\sqrt{1-m/N}\le K/N$.
More explicitly, let $S$ be the diagonal operator multiplying by
$\sqrt{1-m/N}$ on the old labels. The fresh part of $C$ is
exactly $AS$, because deleting the unique marked exit recovers
both the old multiset and the live input. The occupied part has
norm at most $\sqrt{(K+1)K/N}$ by the preceding argument. This
proves the comparison on coherent inputs. The same proof applies
to $B$, and the adjoint comparisons hold with a spare degree.

\paragraph{A unitary on two ports.}
For each partial isometry $A$ form the Hermitian unitary $J_A$.
Define $J_B$ analogously and combine them into the signed gate $U_g$
as follows.
\[
 J_A=\begin{pmatrix}
 I-AA^\dagger&A\\ A^\dagger&-(I-A^\dagger A)
 \end{pmatrix},\qquad
 U_g=J_A\begin{pmatrix}0&I\\I&0\end{pmatrix}J_B .
\]
Then $U_{g^{-1}}=U_g^\dagger$. On an interior input $(f,0)$
the two components are
\[
 A(I-BB^\dagger)f+(I-AA^\dagger)B^\dagger f,\qquad
 A^\dagger B^\dagger f .
\]
Without the interior condition the second component would also contain
$-(I-A^\dagger A)(I-BB^\dagger)f$. This vanishes here because
$BB^\dagger$ preserves total degree and $A$ is isometric on
the interior. The idle operation is identity.

\paragraph{Error on the harmonic subspace.}
Let $f$ be a harmonic unit vector and write $h=D_-^\dagger f$.
In an ordered symmetric bank, extraction is contraction at the
last slot with its square-root count factor. Every opposite-bank
test of surviving fields is disjoint from the extracted slot
and annihilates $f$, so $Ph=h$. Both $PCD_-=0$ and $PD_-C=0$.
Before symmetrization the first append's free Bell half becomes
the second append's entering field on the opposite bank. The two
slots therefore contain an opposite-bank Bell pair in the same
field. Every whole-slot permutation retains such a pair, and $P$
annihilates each summand. In particular
$C^\dagger h=(PD_- C)^\dagger f=0$. On every fixed
bidegree the two exact blocks of multiplication have orthogonal
outputs and their squared norms sum to the input squared norm.
By Lemma~\ref{lem:haar}, with pairing Gram error $O((K+1)^2/N)$
and bounded raw append norm,
\[
              \|PC f\|^2+\|h\|^2=1+O(\beta^2).
\]
The identity extends to superpositions of bidegrees. Each shift
separately is injective on bidegrees, so we can sum its squared
norm over input bidegrees. This argument allows the two different
shifts to land in a common bidegree. Set
$v=f-D_-h$. Then
\[
 \|v\|^2=1-\|h\|^2+O(K/N),\qquad PCv=PCf,\qquad
 \|Cv-PCf\|^2=\|Cv\|^2-\|PCf\|^2=O(\beta^2).
\]
Replacing $A,B$ by $C,D_-$ in the two output components costs
$O(\beta)$ by the interior norm bounds. The resulting components
are $Cv+h$ and zero, by $C^\dagger h=0$. Thus $U_g$ differs
from exact polar multiplication with a blank second port by
$O(\beta)$ in full vector norm, uniformly in the signed control.

\paragraph{Implementation.}
To implement $J_A$, check that the live exit of an upper state
occurs exactly once across the two banks and that the marked pair
has the required sign.
On success delete the pair, recover the entering label, and compute
the rank of the exit among unused labels on the smaller array.
For each interior lower basis label $a$ there are $M(a)$ choices
of a fresh exit. The valid upper labels are in bijection with $(a,j)$,
$0\le j<M(a)$, sorted by that exit. The uniform rank state in
this fiber represents $A\ket a$. Invert its preparation, exchange
$(a,0)$ with the lower state $a$, and leave all other upper
coordinates unchanged. Negate the lower complement. Then undo
the upper coordinate change (including the rank rotation).
This implements $J_A$ even on superpositions of different fiber
sizes. A failure of the uniqueness or sign check simply leaves
the original upper label in a separate sector on which the
operation is the identity. All sector labels can be uncomputed
from the resulting port and occupation data. Sorting, computing the rank, and
preparing the uniform rank state take polynomial time.

The physical substitutions act on ordered bank fields. To perform
the swaps, convert a normalized symmetric basis state to its sorted
multiset and back. For multiplicities $m_i$ in a bank of
length $q$, prepare a uniform rank among $q!/\prod_i m_i!$ distinct
arrangements. Reversible lexicographic unranking uses the same
multinomial count after fixing each successive entry. Recover the
rank and the multiset from the arrangement to erase the auxiliary
labels. This implements the lift even for repeated pairs, and its
inverse reads out occupation coordinates on symmetric inputs.
All counts have polynomial bit length. On other inputs the circuit
retains any unused work. The opposite operation uses the literal
inverse circuit. We account for finite precision on the full
unitaries.
\end{proof}

\section{Degree shifts and pullbacks for translated copies}
\label{sec:base}

The estimates in this appendix must hold even when the register to
be copied is entangled with earlier records. We prove them in two
models, probability $L^2$ of a uniform permutation $\tau$ and
probability $L^2$ of a Haar unitary $H$. All registers in a given
model use the \emph{same} sample. We first show how each column
changes degree. We then use the resulting separation estimates to
pull a test on the output of a copy back to its parent.

\paragraph{Degree bands.}
Let $\Pi_e$ denote the exact orthogonal degree increments of
Appendix~\ref{sec:direct}, using total degree in the Haar case.
In polar coordinates the degree equals list length or total bank
size. A signed step and its adjoint each change degree by at most
one. Write $\Pi_{\le d}=\sum_{e=0}^d\Pi_e$. An estimate for $T$ on
the band through $d$ is an estimate for $T\Pi_{\le d}$. Throughout
this appendix, $\simeq$ denotes operator error bounded by a fixed
polynomial in the working sizes times $N^{-1/2}$, with arbitrary
reference registers. Both the degree bounds and the displacements
are polynomial.

We allow spare degrees for intermediate products and adjoints.
For instance, if $T$ and $T^\dagger$ have degree bandwidth $l$,
then $T^\dagger\Pi_{\le d}=\Pi_{\le d+l}T^\dagger\Pi_{\le d}$.
We can therefore use the estimate for $T\Pi_{\le d+l}$ and take
adjoints. The number of signed steps bounds the bandwidth, even
when the product includes degree projections. All estimates are
restricted to these bands. In Appendices~\ref{sec:base}
and~\ref{sec:radius}, $p$ may denote a local polynomial bound on
list length including the necessary spare degrees. In the final
accounting $p$ again denotes the query parameter of
Theorem~\ref{thm:main}.

\paragraph{Translations and columns.}
Let $s$ be $l$ or $r$, and let $s_j$ alternate with $s_0=s$.
At type $s$ an increasing step uses the corresponding entry of
\[
 (Z_l,Z_r)=(D\tau D,D^\top\tau^\top D^\top)
 \quad\text{or}\quad
 (\widehat Z_l,\widehat Z_r)=(H,H^\top).
\]
A decreasing step uses the inverse of the increasing step from
the opposite type. Write $U_{s,j}$ for displacement $j$ from $s$,
suppressing the hat when either convention works. Cancellation
and transposition give
\begin{equation}
 U_{s_j,k}U_{s,j}=U_{s,j+k},\qquad
 U_{s,j}^{\top}=U_{s_j,j}.
 \label{eq:base-move}
\end{equation}
Indeed transposition reverses the factors and changes their
types. Define
\[
 u=N^{-1/2}\sum_x\ket x,\quad
 J\ket x=\ket{x,x},\quad \phi=Ju,\quad
 \Delta=I-\ket u\bra u .
\]
At selected data positions define the following columns, tensoring
identities on the other positions. The output types and
displacements determine the source type $s$. We list the two
positions of each pair in increasing order.
\begin{align*}
 R_j &= U_{s,j}\ket u ,
 & c(R_j)&=|j|,\\
 B_a &= (I\otimes U_{s,a})\ket\phi ,
 & c(B_a)&=|a|,\\
 S_{j,k} &= (U_{s,j}\otimes U_{s,k})J\Delta ,
 & c(S_{j,k})&=|j|+|k|.
\end{align*}
The source for $S$ includes the whole parent register. Write
$P_C=CC^\dagger$ and let $E_{j,k}$ be the corresponding
uncentered equality projector, obtained using $J$ in place of
$J\Delta$. By (\ref{eq:base-move}),
\begin{equation}
   (U_{s,j}\otimes U_{s,k})\phi
      =(I\otimes U_{s_j,j+k})\phi,\qquad
   E_{j,k}=P_{S_{j,k}}+P_{B_{j+k}} .
   \label{eq:base-common}
\end{equation}
The sum is exactly orthogonal. Thus reversing the displayed
order of a Bell pair retains its signed displacement.

\begin{theorem}[Degree shifts and separation]\label{thm:base-growth}
In both models each column $C$ of the three families satisfies
\[
 \Pi_{e+c(C)} C\simeq C\Pi_e \quad(e\ge0),\qquad
 \Pi_i C\simeq0\quad(0\le i<c(C)).
\]
Consequently $P_C$ and $E_{j,k}$ commute with every degree
projection up to the stated error. For any nonempty translation
$U$, the following bounds hold uniformly in the basis labels.
\begin{equation}
 \bra y U\ket x\simeq 0,\qquad
 \bra u U\ket u\simeq0,\qquad
 \sum_{x,y}\ket{x,y}\bra{x,y}\,\bra yU\ket x\simeq0 .
 \label{eq:base-entry}
\end{equation}
Here $\bra yU\ket x=\operatorname{tr}(\ket x\bra y U)$ acts by
scalar multiplication on the old coefficients. The copy map also
satisfies
\begin{align}
 (\bra u U_{s,j}\otimes I)J &\simeq0
                  &&\text{for every }j,\label{eq:base-remove}\\
 J^\dagger(U_{s,j}\otimes U_{s,k})J
   &\simeq {\bf1}_{j+k=0}\ket u\bra u
   &&\text{if } (j,k)\ne(0,0)
       \text{ and }s_j=s_k .\label{eq:base-intersect}
\end{align}
\end{theorem}

We prove Theorem~\ref{thm:base-growth} in three steps. In the
permutation model we first analyze a single moving register, then
bound the interaction between two copies. In the Haar model we
track contractions between the two banks.

\subsection{One moving register in the permutation model}

We use the full unitary grid of Lemma~\ref{lem:grid}, including
the balancing sector. To compare the exact sample with a
polynomial sequence of grid steps, telescope with unitary
suffixes. The grid bounds below also hold on intermediate lists
outside the harmonic subspace.

\paragraph{The increasing part of a step.}
Decompose a step into
its parts $A,B,C$ increasing, preserving and decreasing length,
respectively. The fresh and marked grid table gives orthogonal
sources and orthogonal ranges for these three partial isometries.
Between the entrance and exit rotations, an increase takes
the centered unused entrance labels to a new pair, copying
the uniform unused exit into the active register. In particular,
fix a residual list $I$ and let $X,Y$ be its unused entrance and exit
sets. Write $u_X,u_Y$ for the normalized uniforms, $P_X$ for
the coordinate projection on $X$, and $D_X=P_X-\ket{u_X}\bra{u_X}$.
After removing the two end rotations, the increasing part acts by
\[
       f\longmapsto
       \sum_{x\in X,\,y\in Y}
       \ket{I\cup\{(x,y)\}}\ket y\,
              \frac{(D_X f)_x}{\sqrt{|Y|}},
\]
writing pairs in entrance--exit order. Because the live $y$ marks
the inserted pair, each output basis label recovers $I,x,y$.
The nonincrease source on list $I$ is precisely $I_{\rm live}-D_X$,
including the balancing block of the grid. Here $I_{\rm live}$
denotes the identity on the live register.

For a list of length at most $p$, the source of $B+C$ after
entrance rotation lies in the span of the occupied entrance
labels and $u$. The range of $A+B$ before exit rotation lies in
the analogous span on the exit side. The unused uniform differs
from $u$ by $O(\sqrt{p/N})$. Between consecutive steps in the
same direction the rotation is $D^\top D$, $DD^\top$ or their
conjugates. These rotations and the individual end rotations
satisfy, by the bridge calculation in Appendix~\ref{sec:gate},
\[
 \|G\|_{\max}=N^{-1/2},\qquad
 \|Gu\|_\infty+\|G^\dagger u\|_\infty=O(N^{-1/2}),\qquad
 |\bra u G\ket u|=O(N^{-1/2}).
\]
Using the unused uniform to complete an orthonormal basis
on each side, the block between these spans has norm at most
$p/\sqrt N+O(\sqrt{p+1}\,N^{-1/2})$. Thus, with primes
indicating the next step, we have
\begin{equation}
 (B'+C')(A+B)\simeq0,\qquad
 (B+C)\ket u\simeq0,\qquad
 \bra u(A+B)\simeq0 .
 \label{eq:base-grid}
\end{equation}
The same entrance estimate bounds the first nonincrease on a
fixed basis input $\ket x$. If the last step increases length,
the active register just before its exit rotation is supported on
at most $p$ recorded exit labels for each list. Projecting onto
any specified output letter after the rotation therefore costs
at most $\sqrt{p/N}$ in norm. The estimate still holds when an
external control specifies which letter to test.

\paragraph{Eliminating nonincreases.}
In a product ending in a nonincrease, (\ref{eq:base-grid}) lets us
replace the preceding step by its decreasing part. A decrease is
itself a nonincrease, so we may repeat the argument. Put $V_i=A_i+B_i+C_i$, $N_i=B_i+C_i$ and
$\eta=\max_i\|N_{i+1}(A_i+B_i)\|$ on the padded lengths in use.
The ranges of $B_i,C_i$ are orthogonal, so
$\|C_i(A_{i-1}+B_{i-1})\|\le\eta$. Telescoping gives
\[
 \|N_k V_{k-1}\cdots V_1-N_k C_{k-1}\cdots C_1\|
       \le (k-1)\eta .
\]
Contractivity makes the error additive. The final nonincrease
is negligible whenever the first one is negligible. The same
conclusion holds for walks of at least $d+2$ steps starting at
lengths at most $d$, since $d+1$ consecutive decreases then
vanish. In the first case we can apply the bound to every actual
prefix and telescope, retaining only the increasing parts
throughout the walk. Starting at $\ket u$ gives the shift for $R$,
and starting at $\ket x$ gives the entry estimate. The controlled
multiplier in (\ref{eq:base-entry}) is a direct sum, so its norm
is the maximum of the individual norms.

\subsection{Two moving permutation registers}

On $J\sum_x\ket x f_x$, the stationary copy of $x$ lets us apply
the preceding fixed-input bound in direct sum over $x$. If only that leg moves, the final
equality test against the other leg is small by the specified
output estimate. Testing $u$ on the moving leg is small by
(\ref{eq:base-grid}). With no movement the corresponding
removal is exactly $I/\sqrt N$. A movement on the untested
leg can be carried to the end in sample coordinates and
preserves the norm. This proves (\ref{eq:base-remove}) and,
on the input $Ju$, proves the degree assertion for $B$.

Suppose now both legs move and $\sum_x f_x=0$. Perform the
first entrance rotations $G_1,G_2$ on both legs, then leave
the second address parked while the first leg makes its
whole walk. The first nonincrease test on either initial
address is small, since for this test we can undo the
other initial rotation and use the retained input letter.
The two entrance addresses refer to the same side of $\tau$.
The norm of their initial equality is the norm of the
entrywise product $G_1\circ G_2$ applied to the parent. If
the directions differ, the rotations are conjugate and this
product is $\ket u\bra u$. If they agree, its norm is at
most $\sqrt{2/N}$ by the Fourier calculation in Appendix~\ref{sec:gate}.

\paragraph{Hits on the stationary address.}
Retain only the increasing parts of the first walk, as justified
above. Immediately before each insertion, separate
the component where the parked address is already occupied
on its side of the list. Its contribution to the next hit
norm is at most its old norm. On the complement, a hit has
to use the new pair. The new exit, if on the tested side,
costs $1/\sqrt{N-p}$ or less by uniformity. For a new
entrance, the first insertion uses the initial equality
bound, with the already estimated first nonincrease error.
Indeed the new pair is marked by the active exit letter,
so testing its entrance reads precisely the inserted value.
On each later insertion, before the interposed rotation
the active leg is supported on at most $p$ recorded letters.
This remains true after restricting to the complement of the
old parked hit. Thus equality after rotation costs at most
$\sqrt{p/N}$. The entrance projection onto unused letters
commutes with equality, and subtracting its unused uniform
component costs at most $1/\sqrt{N-p}$ in this test. All
bounds here are on unit inputs. This proves a recursion with
coefficient one on the previous hit norm. It also explains
why the number of possible placements of a new pair does
not enter the estimate. Explicitly, let $H$ test occupation
of the parked address and $v_i$ denote the vector after $i$
first-leg increases, including their exit rotations. The bound
$\|H v_0\|=O(\sqrt{(p+1)/N})$ follows from the retained input
letter. In the new-entrance case on the old miss component,
writing $z$ for the park, the displayed insertion formula gives
\[
 \|{\bf1}_{x=z}D_X f\|
    \le \|{\bf1}_{x=z}f\|+|X|^{-1/2}\|f\| .
\]
Here the arrays include the park, and the bound holds in direct
sum over $z$ and $I$. At the first entrance the old miss projection
commutes with both the entrance rotation of the other leg and
the two-address equality test. At a later entrance it does not
enlarge the previous recorded support. Thus in either orientation
$\|Hv_i\|\le\|Hv_{i-1}\|+O(\sqrt{(p+1)/N})$.
In this argument $p$ covers all new pairs and $N\ge 2p+2$.

\paragraph{Starting the second walk.}
The test against $u$ on the second register commutes with the
first walk. Its initial norm is small by the one-letter entrance
bound. For an arbitrary parked vector $v$
the nonincrease norm is at most
$\|Hv\|+\|(\bra u\otimes I)v\|+O(\sqrt{p/N})\|v\|$ by the
unused-uniform comparison. Therefore the second leg's first
grid step increases up to the accumulated error. Equation
(\ref{eq:base-grid}) then applies to every later step.
All increases give the degree shift $|j|+|k|$ in the grid.
The polar comparison preserves length and proves the same
shift in the sample space. Testing equality at the end
costs the final specified-output bound, now controlled by
the completed first leg. This proves the centered part of
(\ref{eq:base-intersect}). For the uniform input use
(\ref{eq:base-common}). There is one moving leg if
$j+k\ne0$, and at sum zero the merge of $\phi$ is exactly
$u$.

\subsection{The two banks in the formal model}

In Haar coordinates the role of a hit on an occupied label is
played by a contraction against an opposite-bank field. We track
these contractions even when the parent already carries records. In Lemma~\ref{lem:haar}, write $A$ for the exact
degree increase and $F$ for the exact degree decrease.
These are the only two blocks by the bidegree rule and
are contractions separately. In the increasing direction
an increase adds to the positive bank and a decrease
removes from the negative bank. In the decreasing direction
the banks interchange. Transposition exchanges field roles.

Write $L_q$ for an append to a bank of size $q$ before
harmonic projection. It transfers the active input into
one field of a new pair, puts a normalized Bell between the
other field and the new active output, and applies the
whole-pair symmetrizer with factor $\sqrt{q+1}$. Let $K$
stand for the harmonic projection of both banks. On sizes
through $p$, Lemma~\ref{lem:haar} gives
\[
 A=K L_q K+O(\operatorname{poly}(p+1)/N),\qquad
 F=K T_r K+O(\operatorname{poly}(p+1)/N).
\]
Here the other bank has size $r$ and $T_r$ is the adjoint
of the appropriate reversed append. On a symmetric bank it
is just $\sqrt r\,\bra\phi$ between the active wire and
the specified field of the last pair, returning the other
field as output. Set $T_0=0$. On all symmetric arrays,
including nonharmonic ones,
\[
          \|L_q\|^2\le 1+q/N .
\]
Indeed, factor the symmetrizer into $q+1$ cosets moving
the appended pair. In $L_q^\dagger L_q$ the unchanged
position gives identity, and each exchange gives a swap
of the other fields divided by $N$ by the two Bell legs.

\paragraph{Successive steps.}
For successive steps in the same direction we use
\begin{equation}
 F'A\simeq0,\qquad \bra u A\simeq0,\qquad
 F\ket x\simeq0,\qquad F\ket u\simeq0 .
 \label{eq:base-haar}
\end{equation}
To see the first bound, work before the symmetrizer.
The projection $K$ on the side of the newly created Bell
field can be omitted with error polynomial times $1/N$.
All old opposite-bank tests on that side vanish, and
a new test against a field of the opposite bank has norm
$1/N$ by a single shared Bell leg. Apply the gap estimate
of Appendix~\ref{sec:direct} for the sum of these tests.
Explicitly, if $v$ is a unit harmonic input,
write $v_+$ for the unsymmetrized append without the scaling
factor. Let $K_1$ be the kernel projection on the side of the
new Bell field, $K_2$ the other one. Then
\[
      \|(I-K_1)K_2 v_+\|\le\|(I-K_1)v_+\|
              \le \sqrt{2r}/N.
\]
The $r$ new tests each have norm $1/N$ on $v_+$ by
$(\bra\phi_{ab}\otimes I)(\phi_{ac}\otimes w_b)=w_c/N$,
including arbitrary references. The projection $K_2$ leaves
the newly created Bell untouched. Both projections commute with
whole-pair symmetrization. Thus a following decrease
tests the free Bell half against an opposite-bank field
at cost $1/N$, with at most the polynomial normalization
factors. A final specified letter or uniform test on that
half costs $1/\sqrt N$ before symmetrization. A first cap
against any separate unit input costs at most
$\sqrt{r/N}$. This proves (\ref{eq:base-haar}).

\paragraph{Removing the harmonic projections.}
Working backwards from a final decrease as in
(\ref{eq:base-grid}) bounds its norm by the first decrease
norm plus a linear sum of errors. When these decreases are
small we may replace the exact steps by unprojected appends.
Indeed, on a unit harmonic input $v$,
\[
 \|(I-K)L_q v\|^2
    \le \|Fv\|^2+O(\operatorname{poly}(p+1)/N)
\]
by the append bound and $\|Av\|^2=1-\|Fv\|^2$ on a
fixed bidegree. For superposed bidegrees
$\|Av\|^2+\|Fv\|^2=\|v\|^2$ by applying the identity on each
bidegree and using orthogonality within each family of outputs.
The estimate therefore holds without any orthogonality
assumption between the two families. The replacement error in
norm is at most $2\|Fv\|$ plus
polynomial times $N^{-1/2}$. Telescope with exact prefixes
and raw append suffixes of norm at most
$(1+p/N)^{p/2}$, enlarging $p$ to include total walk
length. This proves the single-leg conclusions, also
for a single moving leg of a split since the stationary
one retains $x$.

\paragraph{A contraction on the second register.}
To start the second walk, track its initial decrease test $T_r$
through the raw appends of the first walk. On a split, the
initial norm of this test is at most
$\sqrt{r/N}$ by the retained label. Appending to the
other bank commutes with this test. On the tested bank
there is an exact identity, with passive wires reordered,
\[
       T_{r+1}L_r=L_{r-1}T_r+K_{\rm new}.
\]
The first term is absent at $r=0$. Expand the append as
the sum over the $r+1$ placements with coefficient
$1/\sqrt{r+1}$. The contraction at the last position includes $\sqrt{r+1}$,
which cancels that factor. The $r$ placements omitting the last position
give the first term, including its normalizations.
The remaining term tests the fresh field alone.
If this is the Bell field its cost is $1/N$. For the
transferred input at the first step the contraction on
the two split legs is $\bra\phi J=\bra u$, zero on the
centered parent. On any later step this input came from
the preceding append as the free half of its Bell pair.
The cap costs $1/N$ before the preceding symmetrizer,
hence at most $\sqrt{p+1}/N$ after it. The symmetrizer
acts only on the list and commutes with the cap on
the two active wires. This bounds the accumulated test
by an additive polynomial loss and products of factors
at most $(1+p/N)^{1/2}$. Indeed, for raw prefixes
$w_i$ after $i$ appends and tested-bank size $r_i$, set
$a_i=\|T_{r_i}w_i\|$, $\gamma=(1+p/N)^{1/2}$. Then
$\|w_i\|\le\gamma^i$, and for $i\ge1$ the preceding estimates
give
\[
    a_i\le\gamma a_{i-1}+
        \frac{\sqrt{p+1}}N\gamma^{i-1},\qquad
    a_i\le\gamma^i\sqrt{p/N}
         +i\,\gamma^{i-1}\frac{\sqrt{p+1}}N .
\]
On superposed counts the output bidegrees in each fixed shift
are distinct, so the same recurrence holds in the direct sum.
Since $\gamma^p\le\exp(p^2/(2N))$, this is polynomial times
$N^{-1/2}$. Returning to the exact first walk costs a polynomial
times $N^{-1/2}$, even with the factor $\sqrt r$ for the test. Thus the second walk
can also use only appends to the stated accuracy.
The final equality costs at most $\sqrt{p+1}/\sqrt N$
by the last Bell half before symmetrization. The argument
for the uniform parent is again (\ref{eq:base-common}).
This proves the remaining formal assertions.

\paragraph{Conclusion of the degree estimates.}
In both models the calculation for increasing steps gives
$C\Pi_e\simeq\Pi_{e+c(C)}C\Pi_e$. Summing the bounds on
the other input increments gives the full displayed degree
claims. Taking adjoints on enlarged bands gives the claims
for the lowering maps and hence for the range projections.
Equation (\ref{eq:base-common}) treats the uncentered
projector as well. This proves Theorem~\ref{thm:base-growth}.
\hfill$\square$

\subsection{Pulling a test to the parent}

A scan records only $P_R,P_B,P_S$. To describe their pullbacks
we allow a larger class of elementary tests, namely
$0,I,P_R,P_B,P_S,E$ at arbitrary compatible positions and
displacements. For a column with $t$ output registers, its support
consists of the one or two positions it acts on. We identify
the remaining positions up to permutation.

\begin{lemma}[Single-test pullback]\label{lem:base-pull}
Let $C$ be a column and $Q$ an elementary test on its output.
There is a single elementary test $Q'$ on the parent, computed
from the labels alone, such that in both models
\begin{equation}
      QC\simeq C Q',\qquad [Q',C^\dagger C]\simeq0 .
      \label{eq:base-pull}
\end{equation}
The corresponding adjoint estimate holds on polynomial bands.
All elementary tests commute pairwise up to $\simeq$.
For any two columns $C_1,C_2$ of type $R,B,S$ ending at $t$ positions,
$C_1^\dagger C_2$ agrees up to $\simeq$ with an operation
using at most $t-1$ positions, built from translations,
reorderings, $J$, $\ket u$, their adjoints, centering,
identity and zero.
\end{lemma}

\begin{proof}
We classify the pullback by the intersection of the supports of
$Q$ and $C$. The constant tests pass through unchanged.

\paragraph{Disjoint or identical supports.}
For disjoint supports, $Q'$ is the original test acting on the
remaining positions. On identical supports take $Q'=I$ for a
matching column and $Q'=0$ otherwise. Here a raw equality $E_{j,k}$
matches either $S_{j,k}$ or $B_{j+k}$. To verify this rule,
observe that different rays have overlap $\bra uU\ket u$ for a nonempty
relative walk. For two pairs, undo their common motions and
use (\ref{eq:base-intersect}) on the two relative walks.
If either split is centered, the rank-one term vanishes.
Two Bell columns agree exactly when their sums agree. At
different sums the overlap is $N^{-1}\tr U$ for a nonempty
relative walk $U$. Its multiplier norm is bounded by the largest
diagonal entry multiplier norm by the triangle inequality, so it
is negligible on the entering band. With both relative
walks empty use $J^\dagger J=I$, $\Delta u=0$.
This also gives the column products on identical supports,
including the centering for two identical $S$ columns.

\paragraph{One shared position with a ray or Bell pair.}
For a ray sharing a position with any pair, use
(\ref{eq:base-remove}) after cancellation. A Bell and a
second pair sharing just one position have negligible cross
norm pointwise. Two Bell contractions sharing one leg
cost $1/N$. Against an uncentered split, retain the other
split leg in its rotated basis. In each orthogonal label
the cap sees one fixed unit vector against a normalized
Bell half, costing at most $1/\sqrt N$. Restricting the
parent by $\Delta$ preserves the bound. Thus in these cases
$Q'=0$.

\paragraph{Two splits with one common position.}
Omit both centerings for the moment and undo the rotations
on the unshared legs. If the two displacements of the shared
position differ, the cross map, up to reordering, is the
multiplier in (\ref{eq:base-entry}). Indeed the first
unshared leg keeps the parent label $x$ while the other
unshared leg specifies the label $y$ for the merge.
The relative translation is nonempty. Hence $Q'=0$ here,
also after restoring the centerings.

Suppose instead that the common displacement is $a$. Write $b$
for the displacement on the other position of the tested pair,
placing the shared position first. Let $C_0$ denote the uncentered
column. After canceling the common rotation, the equality test
compares the parent letter with the remaining leg translated
back by $b$. In symbols, $E_{a,b} C_0=C_0 E_{0,b}$ up to
reordering. On the basis $\ket x\otimes U_b\ket y$ both sides
impose the factor $\mathbf1_{x=y}$. Thus $Q'=E_{0,b}$ inherits
the displacement $b$ unchanged.

For a centered test, subtracting its Bell term on $C_0$ costs
at most $1/\sqrt N$ by the one-position overlap bound. To restore
the centering in $C=C_0\Delta$, observe that
\[
       \|E_{0,b}(\ket u\otimes I)\|=1/\sqrt N
\]
pointwise. It follows that
$\|[E_{0,b},\Delta\otimes I]\|\le 2/\sqrt N$.
This proves (\ref{eq:base-pull}) with both centerings.

\paragraph{Commutators and column products.}
Taking adjoints and multiplying by $C$ or $C^\dagger$
gives $QP_C\simeq C Q'C^\dagger\simeq P_C Q$.
If the second projector is a raw equality, apply
(\ref{eq:base-common}) to its two summands. For the remaining column products,
in the shared equal-displacement case the cross map
between uncentered splits after undoing the unshared
rotations is just $JJ^\dagger$ on two lower positions.
Execute the merge first and restore the two outer
centerings on their respective sides. For disjoint
columns perform $C_1^\dagger$ on the unaffected positions
before inserting $C_2$. All intermediate arities are at
most $t-1$. The other products were computed above.
\end{proof}

To write the answer to $Q$ coherently into a bit, apply $Q\otimes X+(I-Q)\otimes I$, where $X$
flips the bit. The two sides of (\ref{eq:base-pull})
then differ by at most twice the stated error. Each test has a single successor. Following it through a fixed
sequence of contractions therefore costs the sum of the local
errors with coefficient one. The same estimate holds on a
controlled direct sum if we retain the sequence labels.

\subsection{Pullbacks through parallel expansions}
A \emph{parallel expansion} makes disjoint groups of new positions.
It inserts rays or Bell pairs and sends each remaining input
to a group of $f\ge1$ positions by
\[
      \left(\bigotimes_{i=1}^f U_{s,a_i}\right)J_f,\qquad
                J_f\ket x=\ket x^{\otimes f}.
\]
We allow a final reordering and $J_1=I$. This is an exact
isometry in sample coordinates. For a legal tag $\lambda$ let
$C_\lambda$ be the parallel expansion specified by its rays,
pairs and complete graphs, using displacement zero on singletons.
Order inputs by least output position. The empty tag, meaning
all answers zero, gives identity.

\begin{lemma}[Test through a parallel expansion]\label{lem:parallel}
For a parallel expansion $C$ and any output test $P$ there is a
test $b_C(P)$ on the inputs such that
\[
                  PC\simeq C b_C(P).
\]
It is a constant, an elementary test, or the complement of a ray.
For a raw equality one may use its two orthogonal bits. The rule
is common to the two models and computable in polynomial time.
It holds also for writes with arbitrary target bits.
\end{lemma}
\begin{proof}
Undo the final reordering, then classify the positions on which
the test acts.
\begin{itemize}
\item On inputs passed through singly, subtract the actual
displacements from the tested displacements. For a Bell test
subtract the sum. A test meeting an inserted ray or Bell pair
matches just the identical insertion, or the corresponding sum
for a raw equality on a Bell pair. Other such tests give zero
by the support bounds in Lemma~\ref{lem:base-pull}.
\item A ray on a child of a group of size at least two gives
zero by (\ref{eq:base-remove}). A Bell test on two children
gives zero for size greater than two by retaining a third copy
and using the one-position Bell bound. For size two it gives
zero unless its displacement is the sum of the two actual
displacements. In the matching case it pulls back to $P_{R_0}$
on the parent by (\ref{eq:base-common}).
\item A centered split on siblings gives zero unless both
displacements match. The image on the siblings satisfies
their actual raw equality, and a different centered split
has small product with that equality. For a match use identity
minus the Bell answer just computed.
\item On distinct input groups with at least one of size
greater than one, a Bell test vanishes to the stated accuracy
by retaining another child. For a split or raw equality, a
mismatch at any copied group gives zero by the wrong-displacement
bound for a single shared position. Otherwise the equality
tests the two parent letters after undoing the remaining
relative translations on singly passed inputs. Its displacement
at each copied parent is zero. This is an exact equality
pullback before subtracting a possible upper Bell term.
\end{itemize}
When testing two children of a larger group, factor out their
binary copy last. All auxiliary displacements have polynomial
length.

For example, the raw test $E_{a,b}$ on a two-child
group $J[c,d]$ has the following pullback.
\[
 b_{J[c,d]}(E_{a,b})=
 \begin{cases}
 I & (a,b)=(c,d),\\
 P_{R_0}& (a,b)\ne(c,d),\ a+b=c+d,\\
 0 & a+b\ne c+d .
 \end{cases}
\]
For a larger group the middle case gives zero because the third
copy suppresses the Bell term. For two distinct groups of size at
least two, undo all motions on the copied positions being compared.
When the arms match, on the two parent labels $x,y$ the raw
equality acts exactly by $\mathbf1_{x=y}$. A single passed leg is
handled in that same basis after subtracting its displacement.
When an arm fails to match, factor the group last through a
binary copy on that position and a retained sibling. The shared
mismatch bound applies with all other coordinates as spectators.
Writing the answer into a bit multiplies the error by at most
$\|X-I\|=2$.
\end{proof}

\paragraph{Evaluation on a recorded tag.}
Write $b_C(P)(\mu)$ for the bit obtained by applying these rules
to a tag $\mu$. For a projection $P$ let $W_P=I+P\otimes(X-I)$.
When $P=P_{S_{a,b'}}+P_{B_{a+b'}}$ is a raw equality,
the summands are exactly orthogonal. Thus
$W_P=W_{P_{S_{a,b'}}}W_{P_{B_{a+b'}}}$ on a single answer bit.
A complement is a fixed flip followed by the corresponding write.
We evaluate the two recorded bits by XOR, which agrees with OR
on legal tags. Set each missing elementary bit to zero separately
before applying the Boolean rules. For example, $E_{a,-a}$
still contains $P_{B_0}$ for arbitrarily large $|a|$.
By Theorem~\ref{thm:base-growth}, the positive component of
a missing elementary test has negligible norm on the low-degree
input.
If other actual tests precede this write, first move it to the
beginning by the polynomial-band commutator estimate. In a
comparison against predicted answers the preceding predictions
act only on the retained tags and the new bits.

\subsection{Two histories distinguished by the next letter}
The following example illustrates why recovery requires a second
letter on an entangled input. Let
$f=u\otimes g+f_\perp$ with $(\bra u\otimes I)f_\perp=0$.
The second factor may contain old records and a reference.
Feed $J[0,c]f$ to the parser with no other data wires present.
Assume that $|c|$ and the input degree lie within the parsing
bounds, so the scan includes the displayed bits.
The Bell and centered alternatives have amplitudes
\[
      B_c\otimes g,\qquad S_{0,c}f_\perp .
\]
By (\ref{eq:raw}) these are orthogonal and exhaust the state.
Other tests in the same round are small by the pullback estimates.
The first collapse thus has no free parent on the Bell component
and one free parent on the centered component.

Now place a raw copy on the first wire \emph{before} parsing. The
two input components become the single expression
\[
                 (I\otimes I\otimes U_c)J_3 f .
\]
All three ordinary equalities hold after undoing $U_c$.
For the Bell test on the first two wires,
\[
       (\bra\phi_{12}\otimes I)(I\otimes I\otimes U_c)J_3 f
                     =N^{-1/2}U_c f .
\]
The other two matching Bell tests give the same bound after rotation.
To the stated accuracy both components therefore write the same
three-vertex letter. The raw collapse returns $f$. The next letter has its $R_0$
bit on precisely the component $u\otimes g$.

The distinguishing bit has moved from depth one to depth two.
Computing it from the second letter and clearing the old register
by XOR acts unitarily on the two components together, preserving
their relative phase.
Centering the three-vertex parent during the first collapse would
instead annihilate the entire first component.

\paragraph{Checking the inverse on all input amplitudes.}
Allow shifts $a,b$ on the new twins as well. With compatible types
put $M=J[a,b]\otimes I$ and $C'=J[a,b,c]$. Then
\[
 M^\dagger C'=J[0,c]=K,\qquad
 K^\dagger P_{B_c}K=\ket u\bra u,\qquad
 K^\dagger P_{S_{0,c}}K=\Delta .
\]
Indeed $C'=M J[0,c]$, $M^\dagger M=I$ and $K u=B_c$.
These are operator identities, including on old records entangled
with either summand. The remaining $c$ arm is still connected to
the merged twins. The inverse gives two outputs from one parent.
Only if the twins are the entire new group does the inverse leave
a single through wire. This distinction is essential when computing
the old bit from consecutive new letters.

The need for the second letter is already visible at $c=0$.
The old Bell bit is one on the parent $u$ and zero on any unit
parent in $u^\perp$. In both cases, after the split
the contraction against a specified matching Bell pair has squared
norm $1/N$. The three equality answers by themselves cannot be
used to reconstruct the old Bell bit. Keeping the unmeasured
parent for the next scan supplies the missing test.

\section{Reading degree along several words}\label{sec:radius}
We prove Lemma~\ref{lem:clock} in the sampled model. The key
point is to control one register while all other registers move
and earlier readouts remain coherent. We first prove that the
internal equality tests commute approximately with degree, even
at short displacements. We then bound the change in the norm of
a nonincrease test as other registers move. Together these
estimates let us compare each readout using only outward steps.

For unit inputs with Bell errors at most $\rho$, estimates
involving these errors allow a fixed polynomial times
$(N^{-1/2}+\rho)$. The commutator estimates for individual degree
projections require no Bell hypothesis. All norms include the
readout registers retained so far. We allow polynomial
displacements and provide the corresponding spare degrees.
For this proof take $L=100(t+2)^2(R+2)$ as a spare band.
The $t+1$ probes use at most $2Rt(t+1)$ steps. A change of frame
costs at most $2Rt$ steps, and the two-leg comparisons below have
displacements at most $2R+2$ on each leg even after translating a
test to a corner. These bounds also leave room for the adjoints.
A different polynomial range requires a corresponding enlargement
of $L$.

\subsection{Internal address equalities and degree measurements}

At an arbitrary position of leg $i$, choose either incident step.
Rotate to the entrance of its permutation before applying the
permutation itself. This gives a domain or image address of $\tau$.
Convert an image to a domain by $\tau^\dagger$ when comparing
addresses. Thus the two endpoints of an internal permutation edge
give the same test. Denote by $E_{ij}(a,c)$ the pulled-back
projector onto equality of such addresses on legs $i,j$ at signed
displacements $a,c$ from the current origins. Suppress both choices
of incident direction. The other legs are identities. Under joint
translations these tests just change their displacement indices.

\begin{lemma}[Degree compatibility of internal comparisons]
\label{lem:radius-internal}
Each $E=E_{ij}(a,c)$ commutes with every degree projection to
the stated accuracy on polynomial bands, uniformly even at small
displacements. For inputs $v$ as in Lemma~\ref{lem:clock} we have
$\|Ev\|\le\rho+\poly(L)N^{-1/2}$ whenever
$d+6<|a|+|c|\le2R+4$.
For a larger displacement the same bound holds with $\rho$ taken
over Bell lengths through $|a|+|c|$.
\end{lemma}
\begin{proof}
If a column $C$ has degree shift $k$ up to negligible error
on each band, then $CC^\dagger$ commutes with the degree
projections up to negligible error. Indeed
$\Pi_{e+k} C\simeq C\Pi_e$ by summing over input degrees, and
the adjoint equation follows by duality. Enlarge all bands by
the length of the columns for the duality argument. This works
for a partial isometry also, and for sums of polynomially many
orthogonal range projections which have different costs.

\paragraph{Reduction to two half rotations and two walks.}
Recall $J\ket x=\ket{x,x}$. Set $D_+=D,D_-=\bar D$,
$\tau_l=\tau,\tau_r=\tau^\dagger$ and $R_l=I,R_r=\tau$. At type $s$ a signed step of sign $\sigma$ is
$Z_{s,\sigma}=D_\sigma\tau_sD_\sigma$. The map from the common
domain to a position of type $s$ using incident sign $\nu$ is
$H_s(\nu)=D_{-\nu}R_s$. In fact the entrance address is obtained
by $D_\nu$, followed on the image side by $\tau^\dagger$ to convert
to the domain. Thus the tested range is the image of $J$ followed
on the first leg by $U_{s,a}^\dagger H_{s_a}(\nu)$, and likewise
on the other leg. If $a\ne0$ the return walk has sign
$\sigma=-\operatorname{sgn}(a)$. When $\nu=\sigma$ use
\[
 Z_{s_a,\sigma}H_{s_a}(\sigma)=D_\sigma R_{s_{a+\sigma}}
                                      =H_{s_{a+\sigma}}(-\sigma).
\]
This cancels one full step. The remaining path consists of a
half rotation followed by $h$ full steps, with
$|a|-1\le h\le |a|$. Whenever $h>0$ the remaining half map
is $D_\sigma R_{s'}$ for its new type $s'$, so the first
entrance rotation including that half rotation is $D_\sigma^2$.
The second leg similarly has $|c|-1\le k\le |c|$.
Use $h=0$ when $a=0$, and $k=0$ when $c=0$. Denote the two
remaining signed lengths by $j_1,j_2$, with $|j_1|=h$, $|j_2|=k$.

\paragraph{Addresses on the same side.}
When both remaining half maps start on the same side, a common
$\tau$ passes through $J$ as $(\tau\otimes\tau)J=J\tau$
and drops out of the range projector. A stationary leg retains
the original label in a deterministic rotated basis. If just one
leg moves, undo that stationary rotation for the estimate. At each
fixed retained label the moving leg's first turn on a basis state
has small occupied and uniform components by Appendix~\ref{sec:gate}.
The one-leg bound (\ref{eq:base-grid}) then gives shift $h+k$,
uniformly in the retained label. With both
legs moving, identical turns have entrywise square of norm
$\sqrt{2/N}$, and conjugate turns have entrywise product
$\ket u\bra u$. In the conjugate case split off the parent
direction $u$. The two half rotations are conjugate as well,
so their tensor product fixes $\phi$ exactly. Full walks then
give the moved Bell with the signed sum of their displacements.

When both legs move, the first two
entrances have negligible equality after centering the parent
in the conjugate case, and each entrance has negligible
uniform and occupied-address components because of the retained
copy. During the first walk keep the other input at its address
after the entrance rotation. Each increase retains the old list and adds just
one marked pair. The parked test on the old list carries its
previous norm, and the new field contributes either a fresh
uniform exit or an input equality. After the first insertion,
the active query is supported on recorded exits before a flat
turn. Thus the latter equality costs at most the square root
of the list size divided by $\sqrt N$, plus the unused uniform
subtraction of norm $O(1/\sqrt N)$ in this equality. At the
first insertion use the stated entrywise product. This proves
additive growth of the parked test, and the other walk can
also start by increasing. All subsequent steps increase by
the one-register estimate (\ref{eq:base-grid}). Hence the column has degree
shift $h+k$ in the sampled harmonic coordinates. In the
conjugate case the omitted uniform line is the Bell after
the half rotations. Its full walks give a moved Bell column
of cost $|j_1+j_2|\le |a|+|c|$. These two range
projections are orthogonal. With neither leg moving the
half-rotation range projection already commutes with degree.
This proves the assertion in the same-side case, including
the possible Bell exception for the distant test.

\paragraph{Fresh and marked arrays.}
We will use the following chart calculation both for opposite
sides and for transport through other registers. Fix a residual
list $J_0$ and orient the unused sets as entrance and exit, each
of size
$m=N-|J_0|$. Write $u_x,u_y$ for their normalized uniform
vectors. On an exact harmonic input let $f$ be the fresh array
indexed by entrance $x$, and $g$ the marked array indexed by
$(x,y)$ with query $x$. Spectators are implicit. The zero sum
in the exit field gives $(I\otimes\bra{u_y})g=0$. With
$w=f\otimes u_y+g$ the output fresh and marked arrays are
\[
 f'=(\bra{u_x}\otimes I)w,\qquad
 g'=\big((I-\ket{u_x}\bra{u_x})\otimes I\big)w,\qquad
 \|w\|^2=\|f\|^2+\|g\|^2 .
\]
This is exactly the completed grid table on the indicated input.
The balancing input component vanishes by the zero sum.

\paragraph{Addresses on opposite sides.}
Before the deterministic half rotations, the intermediate
projector is
\[
 P(\tau)=\sum_{x,y}\ket{x,y}\bra{x,y}\,{\bf1}_{\tau(x)=y}.
\]
Let $\mathcal J$ denote the harmonic grid embedding and $D_{\rm edge}$
the diagonal grid test for membership of the controlled pair $(x,y)$.
We have
\[
 \mathcal J P \simeq D_{\rm edge}\mathcal J .
\]
To prove this comparison, apply the sampled permutation to a
separate copy of $x$, test for $y$, then undo the call. In the forward chart
the entrance of $w$ is pinned to $x$. Both $\|f'\|$ and
$\|g'-w\|$ are $\|w\|/\sqrt m$. In the marked output $w$
the fresh summand after testing $y$ costs at most $\|f\|/\sqrt m$.
The retained term is the original list restricted to $(x,y)$
with query $y$. Both marked fields are now fixed. In the reverse chart,
projecting away either unused uniform changes this array by at
most its norm divided by $\sqrt m$. On the product of the two
orthogonal complements the reverse chart simply restores $x$
in the query register. The bounds sum in squares over residual
lists and the two external controls. Use the grid comparison
for the full forward-test-reverse circuit on the exact input.
Since $D_{\rm edge}$ preserves length, the displayed estimate
gives the degree commutator and also
$\|(I-D_{\rm edge})\mathcal J P\|\simeq0$.
When taking adjoints provide room for the one extra degree of
$P$ as well as both walks.

Let $U$ be the deterministic half rotations followed by the
outward walks. On $\mathcal J P$ we may first restrict to
$D_{\rm edge}$ at small vector cost. List by list a first moving
entrance is now the image of a vector supported on at most $L$
occupied labels under the flat turn $D_\sigma^2$. Its occupied
norm is at most $L/\sqrt N$ and its full-uniform norm is
$O(\sqrt{L/N})$ by Appendix~\ref{sec:gate}. This argument works
on the full grid, including after restriction to $D_{\rm edge}$.
If both legs move, their initial entrances are on opposite sides
of $\tau$. Therefore on the first new pair the parked test
concerns the fresh exit. Thereafter the parked calculation
above applies without any centering hypothesis. This gives
$UP$ degree shift $h+k$, now using that $P$ itself preserves
degree to the required accuracy. Consequently
$UPU^\dagger=(UP)(UP)^\dagger$ has the asserted commutation.
For $|a|+|c|>d+6$ the shift $h+k\ge |a|+|c|-2$
exceeds $d$, so the corresponding column adjoint has small
norm on degree through $d$. The sole remaining column was the
moved Bell, bounded by the indicated Bell hypothesis.
\end{proof}

\paragraph{Distant equalities after earlier probes.}
The bounds for distant equalities persist through a polynomial
sequence of probes at polynomial radii. Distances here are measured
relative to the \emph{original} $d$. Conjugating a test by the
walks in (\ref{eq:radius-F}) shifts its indices. The commutator
bound holds at the new indices regardless of distance. Write each degree
readout as a single isometry with an index register. Moving
the test through a readout costs at most the square root of
the number of possible degrees times the largest commutator norm,
since the answer labels are orthogonal.
More explicitly, with $x$ a corner and $E'=U_x E U_x^\dagger$,
\[
 \|(I\otimes E)\mathcal F_x f-\mathcal F_x E f\|^2
    =\sum_m\|[E',\Pi_{tR+m}]U_x f\|^2 .
\]
Use the corresponding offset for a smaller radius. The displacement
indices of $E'$ are $a-x_i,c-x_j$, either of which may be small.
We use the distant equality estimate only for $E$. For $E'$ we
need just the commutator estimate.
With $\epsilon_L=\poly(L)N^{-1/2}$ chosen to dominate the individual
commutator and grid errors and the two-leg estimate above, after $s$
readouts the resulting bound is
$\rho+(1+s\sqrt{L+1})\epsilon_L$. This does not require degree
through $d$ after probing.

\subsection{A displaced nonincrease test}

Write $A,B,C$ for the increasing, level and decreasing
parts of one completed grid step including its exterior
rotations. These are partial isometries with orthogonal
sources and orthogonal ranges, each shifting grid length by
its indicated amount. This follows from the fresh and
marked table of Lemma~\ref{lem:grid}. For successive
steps in one direction the second nonincrease on the first
nondecrease has negligible operator norm.
\[
  \|(B'+C')(A+B)\|\simeq 0 .
\]
Before the interposed turn, the first nondecrease has the
query supported list by list on recorded exit labels and the
uniform vector. After the turn, the second nonincrease takes
inputs in the span of the recorded entrances and uniform.
The turn matrix is flat and has negligible overlaps between
these two spans by the Fourier estimates
$\|Gu\|_\infty+\|G^\dagger u\|_\infty=O(N^{-1/2})$ and
$|\bra uG\ket u|=O(N^{-1/2})$ for the turn $G$.
These estimates hold also on the full low-length grid.
In particular a monotone walk of length at least $d+2$
from degree $d$ ends by increasing, up to negligible error.
Indeed, working backwards from a final nonincrease leaves only
the preceding decreases. More than $d$ consecutive decreases
vanish.

On leg $i$ apply the single-leg walk $W_a$ to displacement $a$.
Let $L_{i,a,\delta}$ denote this walk followed by the
nonincreasing part $B+C$ of the next step in direction $\delta$.
Evaluate the final test on the completed grid, starting from
the harmonic image of the exact translated vector. The one-register estimate proves
$\|L_{i,a,\delta}v\|\simeq0$ when $|a|>d+10$ and $\delta$
points outwards.

\subsection{Transport through the other registers}

Fix $i,a,\delta$ with $|a|>d+10$ and $\delta$ outward.
Park the first address after applying $W_a$ and the rotation
entering the next permutation. In each list let $H$ project
onto the used labels on that side. The nonincrease source
is the sum of $H$ and the unused uniform projector. Its
norm on an input is within $O(\sqrt{d'/N})$ of the joint
norm of
\[
                       (H f,\;\bra u f)
\]
on grid lengths through $d'$, by changing the unused uniform
to the full uniform in the second component. This direct-sum
norm will keep the coefficient of the previous error equal to
one when we combine the two tests.

Walk a different leg by one step. The uniform part is unchanged.
For the parked label $z$, the predicate that $z$ belongs to the
residual list commutes with the chart. Its outgoing norm is bounded
by the incoming hit norm. A new hit on the exit side is contained
in equality with the outgoing query. For a new hit on the entrance
side let $M$ test $z=x$ on the marked array. The displayed chart
formula gives
\[
 \|M g'\|\le\|M w\|+m^{-1/2}\|w\|,\qquad
 \|M w\|^2=\|M f\|^2+\|M g\|^2 .
\]
Here $M$ on the fresh array compares $z$ to its query. The first
inequality uses the fixed uniform factor in the subtracted term,
and the second uses orthogonality in the exit field. Thus the
first term is exactly the incoming query equality norm. These
bounds hold jointly over $z$ and the residual lists, with
$m^{-1/2}$ replaced by $(N-d')^{-1/2}$. Comparing exact harmonic
prefixes to this grid step gives the claimed estimate, also in
reverse with fields exchanged.

To combine these bounds, write $h,h'$ for incoming and outgoing
hit norms on the parked register, $u_*$ for the common full-uniform norm and $e_x,e_y$
for the incoming and outgoing equality norms at the permutation.
The residual-list and new-field bounds give
$h'\le h+e_x+e_y+O(\epsilon_L)$. The residual predicate commutes
with the entire chart on that list, so its contribution is at most
$h$ even if the marked edge is coherently removed. Consequently
\[
 \sqrt{(h')^2+u_*^2}\le
 \sqrt{h^2+u_*^2}+e_x+e_y+O(\epsilon_L).
\]
Changing back to the unused uniform before and after this estimate
costs $O(\epsilon_L)$, with coefficient one on the old nonincrease
norm.

In exact sample coordinates every equality just used is one
of Lemma~\ref{lem:radius-internal}, still with the same
displacement $a$ on leg $i$. Other walks can be commuted
to the end of that equality contraction and preserve its norm.
In particular these equalities are still small after any
preceding probes, by the degree compatibility already proved.
This argument concerns only two legs at a time and uses
no sum over the other legs' states.

\subsection{Holding one wire at its destination}
We now reduce the comparison in Lemma~\ref{lem:clock} to outward
steps. Let $r_0$ denote a common radius for a prefix of probes, with $r_0>d+10$. Let $y$ be the next destination,
with $r_0\le |y_j|\le R$ for every $j$. Fix a wire $i$ and let
$\delta=\operatorname{sgn}(y_i)$. We claim that on the actual prefix
followed by translation to $y$, the next step on $i$ in direction
$\delta$ increases degree except for error
$\poly(b+1)(N^{-1/2}+\rho)$ for the radii used here.

\paragraph{Outward comparison.}
Consider a length readout $\Gamma f=\sum_e\ket e\otimes\Pi_e f$
immediately before a one-wire walk of $k\ge0$ steps of sign
$\delta$. The readout changes the norm of the final nonincrease
test in direction $\delta$ by a negligible amount. Indeed, on
the grid,
\[
 (B_{k+1}+C_{k+1})Z_k\cdots Z_1
 \simeq (B_{k+1}+C_{k+1})C_k\cdots C_1 ,
 \qquad Z_j=A_j+B_j+C_j .
\]
Peel from the last step using the estimate above, with contractive
factors on both sides. The lowering product is homogeneous in length.
The final test has source projector commuting with length. Thus
distinct incoming lengths contribute in squares, also for $k=0$.
Compare the whole walk on exact harmonic inputs with and without
readout by Lemma~\ref{lem:grid}. The degree offsets in an answer
register merely relabel its basis.

\paragraph{Change of coordinates.}
Translate wire $i$ to $y_i$ at the outset and express every
earlier probe in these coordinates. Let $x$ be one of the earlier
corners. Immediately before its readout the other wires are
at $x_{-i}$. In the chosen coordinates that readout acts by
\[
        (I\otimes W)\Gamma W^\dagger,\qquad
        W=U_{i,y_i-x_i},
\]
suppressing offsets and using the type at $x_i$ for the start of
$W$. This identity is exact by cancellation of sample walks. The
walk $W$ has length zero or goes in direction $\delta$, because
$|x_i|=r_0\le |y_i|$. Apply the outward comparison to $W^\dagger f$
to bound the change in the test norm on $f$. Hence an outward
comparison suffices for every earlier corner.

The complete itinerary of the other wires is from the origin through
each earlier corner in order, ending at $y_{-i}$. The frame change
is exact since translations on different wires commute at each
sample. Initially the tested norm is small by the single-wire
estimate. At each intermediate move the transport calculation above
adds only the two distant equality norms and the grid error.
Indeed the encountered state is the translated output of the
completed probes up to that point. In the original coordinates the
parked address still has displacement $y_i$. Lemma~\ref{lem:radius-internal}
and its readout consequence bound these equalities independently of
the nonincrease estimate. At each readout apply the preceding
comparison. In the original coordinates these equality tests use
$|a|=|y_i|>d+10$ and $|c|\le R$ even at the two ends of each
individual move. There are at most $2Rt(t+2)$ moves and $t+1$
readouts. Thus the final nonincrease norm is at most
\[
 O\!\left(L\left[\rho+(1+(t+1)\sqrt{L+1})\epsilon_L\right]\right).
\]
Here the one-wire errors from peeling a walk of up to $2R$ steps and
the one-wire grid comparisons are absorbed into $\epsilon_L$.
The estimate holds on the whole state and never divides by the
probability of a readout.

\begin{proof}[Proof of Lemma~\ref{lem:clock}]
At such a destination a further outward step $Z$ on $i$ shifts
the degree reading by one.
\[
       \sum_e\ket{e-1}\otimes\Pi_e Z f
        \simeq (I\otimes Z)\sum_e\ket e\otimes\Pi_e f .
\]
In this proof errors include the displayed dependence on $\rho$.
On the grid replace $Z$ by its increasing part on both inputs.
The nonincrease norm on the degree-resolved input is the same,
because its source commutes with length. The identity is exact for
the increasing part. Compare the two full steps on the two exact
inputs by the grid estimate.

\paragraph{Reduction of the radius.}
To reduce $R$ to $r_0=d+16$, replace probes in chronological order
so the earlier prefix already uses $r_0$. In the current probe
increase each coordinate magnitude from $r_0$ to $R$ one step
at a time, subtracting $\sum_j|y_j|$ in its answer. The preceding
identity cancels each new unit against the offset. Undoing the
walk cancels the extra gate as well. This compares the two radii
on that prefix. The later probes are isometries, so the sum
of these costs proves the second assertion.

\paragraph{Covariance under a signed step.}
Compare the process that begins with a step $Z$ of sign $\delta$
with the process that takes that step at the end. At each
stage align the previous answers by the claimed shifts. Let $f$
and $f'$ be the two actual prefixes before the current probe, with
$f'$ on the changed types, and let their discrepancy be
$\|f'-Z f\|$ after alignment. Denote the two current probe maps by
$F,F'$ and the answer shift by $S$. If $\delta\sigma_i=1$ compare
$F' Z f$ to $S Z F f$ on the original prefix. In original coordinates
the changed corner has one extra outward step, giving the identity
above. If $\delta\sigma_i=-1$ compare $F' f'$ to
$S Z F Z^\dagger f'$ on the \emph{changed} prefix. In changed
coordinates the original corner has one extra outward step.
In this case apply the outward comparison from the changed
corner of displacement $x$ to $x-\delta\mathbf e_i$ and undo the
unit answer shift. Here $\mathbf e_i$ is a coordinate basis vector.
The initial vector $Zv$ has degree at most $d+1$, and
$R>(d+1)+10$. Its required Bell lengths through $2R$ pull back
to lengths through $2R+1$ on $v$ since one endpoint has moved
by one unit. In either case the triangle inequality and isometry
give at most the previous discrepancy plus the local error.
At most $(t+1)(tR+1)$ one-unit comparisons suffice for both claims.

\paragraph{Coherent controls.}
For retained controls, including a processing order in superposition,
apply these inequalities in direct sum. For example, the sum over
controls of squared maximal Bell norms is at most the sum over
original pairs and lengths of their squared norms on the joint
input. Indeed bound a maximum by a sum on each control, relabel
back to the original order, and exchange sums. The number of
possible test indices is polynomial even with variable packet size.
This proves the same polynomial estimate without conditioning on
a history or summing errors over permutations.
\end{proof}

\section{From data wires to one block letter}\label{app:outer}
We derive Lemma~\ref{lem:expose} from the local encoding of
Section~\ref{sec:finish}. The central issue is the transition
between a query register and a data register. A reverse query
can act on inputs outside the image of a copy, so we specify the
domain of each operation before analyzing a triple.

Throughout this appendix we use probability $L^2$.
An oracle matrix acts on the query by pointwise multiplication
at the sampled group element. The degree of a coefficient is
the least total degree of a representing polynomial in entries
and their conjugates. We always use the whole space of degree
\emph{at most} the indicated bound, with arbitrary references.
For independent groups use the tensor products of the orthogonal
degree increments of Appendix~\ref{sec:direct}, summed up to the
total bound.
Write $\mathcal P_{\le d}(\tau)$ for the permutation band and
$\mathcal H_{\le d}(H)$ for the Haar band. The constant function
is the vacuum. The polar coordinates of Appendix~\ref{sec:direct}
give private isometries on these spaces. The registers for a
formal Haar variable $H$ represent coefficients. They require
neither a sample of $H$ nor gate access to it.

\subsection{A uniform comparison for variable numbers of registers}
A string $\mathbf s$ of $k$ letters $l,r$ specifies the types of
an ordered tensor product $\mathcal Q_{\mathbf s}$ of $k$ data
registers, each of dimension $N$. Use the following contractions
on data and coefficients.
\begin{itemize}
\item On a register of type $l$ a step to $r$ uses $D_c\tau D_c$
on the source and $H_c$ on the target, for $c=0,1$. For any
matrix set $M_0=M$ and $M_1=\bar M$. Thus
$D_0=D$, $D_1=\bar D$, $H_0=H$, $H_1=\bar H$. On a step from
$r$ to $l$ use their adjoints.
\item Insert $u=N^{-1/2}\sum_x\ket x$ of either type, or remove
a register by $\bra u$. Split a register by $J_*\ket x=\ket{x,x}$
with both output types unchanged, or merge two registers of
one type by $J_*^\dagger$. A merge annihilates unequal labels.
\item Reorder registers with their types. The target action on
any auxiliary register is the identity.
\end{itemize}

\begin{definition}[Comparison of the entire register bands]\label{red:wire}
Let $h$ be a fixed nondecreasing integer-valued polynomial bound.
For every polynomial working size $b$ require linear maps
\[
 E_{\mathbf s}:\mathcal Q_{\mathbf s}\otimes
           \mathcal P_{\le b-k}(\tau)
   \ \longrightarrow\
      \mathcal Q_{\mathbf s}\otimes\mathcal H_{\le h(b)}(H)
                                  \otimes\mathcal K,
                       \qquad k\le b ,
\]
with a common auxiliary space and a specified vacuum.
On smaller degree bands use the restrictions of these same maps.
At working size $b$, let $\delta_b$ bound the following errors.
\begin{enumerate}
\item The Gram defect $\|E_{\mathbf s}^\dagger E_{\mathbf s}-I\|$
is at most $\delta_b$. The empty vacuum maps to the joint vacuum
within $\delta_b$.
\item For $k+d\le b$, the operator norm of the output above
formal degree $h(k+d)$ on $\mathcal Q_{\mathbf s}\otimes
\mathcal P_{\le d}(\tau)$ is at most $\delta_b$.
\item For $k+d\le b-1$, every displayed operation $M$ with target
counterpart $\widehat M$ satisfies
\begin{equation}
  \|(E_{\mathbf s'} M-\widehat M E_{\mathbf s})
                |_{\mathcal Q_{\mathbf s}\otimes
                       \mathcal P_{\le d}(\tau)}\|
       \le\delta_b.                                    \label{red:register}
\end{equation}
Compare in the full probability space with any spare output
degree needed. This includes merges and removals on their
entire input spaces. For a reordering it is enough to check
adjacent swaps, allowing their quadratic cost below.
\item A polynomial circuit controlled coherently by the types
and count implements $E_{\mathbf s}$ within $\delta_b$ on
the band in polar coordinates, in vector operator norm
including all work. The comparison includes the actual
output auxiliary, with other work blank. It uses no ideal
oracle. A common padded unitary and its literal inverse are
available.
\end{enumerate}
Require $\delta_b\le \operatorname{poly}(b+1)N^{-1/2}$
before synthesis. The circuit precision is charged separately.
All constants and polynomial exponents are uniform in $k,d$
and the type string.
\end{definition}

The operator norm bounds apply to coherent inputs. In particular,
(\ref{red:register}) fixes the relative phases between different
register counts. If the output initially has larger support but
satisfies the stated tail bound, we may truncate it mathematically
at $h(b)$. Each condition incurs at most a constant times the
tail cost. This truncation requires no physical postselection.
Choosing the caps below without a fixed-point assumption requires
$h$ to be independent of the larger working size.

\paragraph{The single-step bound $\lambda$.}
For a degree $d$ in Appendix~\ref{sec:direct}, the completion
Gram column error is $O((d+1)/N)$ since
$\binom dj j!/(N-d)_j\le(d/(N-2d))^j$ when $N>2d$.
The conditional residual loss in the grid proof is also
$O((d+1)/N)$ in squared norm. For one missing slice, sum
$\|v_x\|^2/(N-d)^2$ over $y$ and $x$, then over the $2d$
fields, and apply the constant gap. The lower-degree component
is bounded in norm by $O(\sqrt{(d+1)/N})$ on this one
increment. Cauchy--Schwarz over $0\le d\le t$ gives
$O((t+1)/\sqrt N)$ on the whole band. The extra errors of
Lemma~\ref{lem:rail-grid} are at most
$O(\sqrt{(t+1)t/N}+t/N)$ by the fresh and hit estimates,
with a constant number of length shifts. This proves the
single-step estimate used below.

\subsection{Encoding the entire coefficient band of a triple}
Write $\lambda(t)=C(t+1)/\sqrt N$ for a bound large enough
for Lemma~\ref{lem:grid} and the marked multiplication formula of
Lemma~\ref{lem:rail-grid} on all degrees through $t$, with fixed spare
degrees. The preceding calculation gives an absolute constant
$C$, which we enlarge to cover the finitely many signed versions.
Put
\[
  H_* = h(b),\quad t_*=10(b+H_*+10),\qquad
  e_b=(b+1)^6\delta_b+(H_*+1)\lambda(t_*).
\]
We suppress negligible gate precision in the following bounds.

\begin{lemma}[Triple encoding]\label{red:triple}
Under Definition~\ref{red:wire}, put $F=\rho^\dagger D\tau D\pi$
for three independent permutations. There is a private linear
map $J$ (denoted $J_F$ in Lemma~\ref{lem:expose})
\[
 J:\mathcal P_{\le b-4}(\pi,\tau,\rho)\longrightarrow
            \mathcal H_{\le H_*}(G)\otimes\mathcal E
\]
with Gram defect, vacuum error and coherent circuit error
$O(e_b)$. On inputs of total degree at most $d\le b-4$,
the component of $J$ above degree $h(d)$ has operator norm
$O(e_b)$. On inputs through degree $b-7$,
\begin{equation}
               \|J F^\mu-G^\mu J\|=O(e_b)              \label{red:full}
\end{equation}
for every signed mode $\mu$. Here $G$ is a single formal
Haar variable and the query can be arbitrarily entangled with
the three samples. Translating $G$ absorbs fixed efficiently
implementable unitary factors at either end of $F$.
\end{lemma}

\begin{proof}
Use the two exterior lists oriented as $\pi,\rho$. In ordered
symmetric coordinates each record has a domain field $x$ and
an image field $y$. Use every $y$ as a data register, of type
$l$ on the left and $r$ on the right. Leave the $x$ fields
untouched. Apply $E_{\mathbf s}$ to the data and the middle
list. Denote this unprojected operation by $\widetilde E$.
In intermediate comparisons the public wire can also be
designated as one more data register. Counts of the two
exterior lists stay in the output. Hence the action on their
orthogonal sum has Gram defect bounded by the same $\delta_b$.

\paragraph{Exterior harmonicity.}
Let $L$ project onto distinct inputs and distinct outputs
within each exterior list. An equality of $y$ fields of one
type is $J_*J_*^\dagger$, and a one-field uniform test is
insertion after removal. Thus intertwining either test or its
complement costs $O(\delta_b)$ when the named registers are
addressed directly. If only adjacent positions are available,
move the selected positions by at most $O(b)$ adjacent swaps
first. The $x$ tests commute exactly. Hence the product of
all distinctness tests commutes through $\widetilde E$
to $O((b+1)^3\delta_b)$ by telescoping. Projection onto
symmetry of whole records is an average of reorderings, at
most $b^2$ adjacent swaps each, so it costs $O((b+1)^2\delta_b)$.
There is no factor for the number of permutations. The validity
and symmetry projections commute.

Consequently the vector after these two projections differs from
the encoded harmonic input by $O((b+1)^3\delta_b)$ on the unit
ball. Each one-field uniform test on that projected vector
has norm at most the same order by the preceding intertwining.
In a valid list of length $m$, normalizing the uniform
functional on the unused labels in place of the full set
changes the row by the factor $\sqrt{N/(N-m+1)}$.
By the gap in Appendix~\ref{sec:direct}, squared distance from exterior
harmonicity is at most twice the sum of these squared
unused-uniform test norms. We may therefore project to the
exterior harmonic subspaces at a total cost
$O((b+1)^4\delta_b)$. Denote the resulting mathematical map
by $E^0$, also using this notation when the wire is added
to the data. It has the same formal degree bound and at most
the indicated extra Gram defect.

To see the uniform-test bound explicitly, before the two
projections the tests on $x$ still vanish because $\widetilde E$
acts trivially on all $x$ fields. A test on $y$ vanishes on the
original harmonic vector and thus costs only the intertwining
error. The two projections can increase either norm by at most
the distance just estimated. This also applies when an external
query wire is designated as data.

\paragraph{Circuit on the exterior lists.}
First lift each sorted valid list to its normalized orbit sum. Generate a uniform ordering, permute the records and
erase the ordering by computing it from the distinct input labels.
Apply the circuit for $E_{\mathbf s}$ on the ordered fields.
Invert the lift separately at each retained list count. Its action
on the projected symmetric valid component is exact. Keep all
work on the orthogonal component.
The extra error in this implementation is at most
twice the distance just bounded plus the original circuit error.

\paragraph{Query and data registers.}
For one exterior multiplication, apply Lemma~\ref{lem:rail-grid}
in the direction from domain to image. Write $\partial$ for singling
out the last pair with scalar $\sqrt m$, write $J_x,J_y$ for
merging the query with that field, put
$\Delta=I-\ket u\bra u$, and $\phi=J_*u$. With
\[
 Z_x q=(\Delta q)_x\,\phi_{yQ},\qquad
 Z_y q=(\Delta q)_y\,\phi_{xQ}
\]
the expression is
\begin{equation}
 L\left(\ket u\bra u_Q+\partial^\dagger Z_x
      + Z_y^\dagger\partial
      + \partial^\dagger J_y^\dagger
                 (\Delta_x\otimes\Delta_y)J_x\partial\right)L .
                                                        \label{red:grid}
\end{equation}
On harmonic inputs this differs from actual multiplication
by at most $\lambda(t_*)$. In this orientation
the query $Q$ is external before the call and data afterwards.
In the first term contract an external uniform and insert a
data uniform. In the second term prepare $y,Q$ by insertion
and split. In the third term contract $x,Q$ externally and
transfer $y$ through $\Delta$ to the new data wire. In the
last term $J_x$ acts externally and $J_y^\dagger$ splits a data
register. Every $\Delta$ on data uses the uniform comparison and
the identity. Selecting a pair fixes a position and contributes
a scalar. Insertion uses the whole-record symmetry average. For the reverse orientation
use the adjoint expression with the roles of input and output
reversed. Its data contractions require the merge and removal
hypotheses on the full space. These include vectors orthogonal
to the image of the corresponding insertion.

On an ordered symmetric vector, selecting the last pair and
multiplying by $\sqrt m$ realizes $\partial$. Moving the
unprojected $\widetilde E$ across this selection may break
symmetry. Extend selection as the scaled identification of the
last slot on the whole ordered space. Use the same extension on
both sides. At insertion explicitly apply the whole-record symmetry
average. On symmetric inputs with symmetric residual lists these
are the specified maps. On all other inputs their norms are still
at most $\sqrt m$. Passing the encoder through an intermediate term
therefore needs only ordered-wire comparisons and the symmetry
estimate.

\paragraph{Error for one exterior step.}
Move $\widetilde E$ across each term on unrestricted ordered
tensors. The two cuts and the symmetry averages cost
$O((b+1)^3\delta_b)$ each, all other data operations cost at
most $O((b+1)^2\delta_b)$ each, and the product of the
distinguished-position scalars is at most $b+1$. There are
four terms and at most three neighboring output lengths per
input length. Each length-shift block has orthogonal output
counts for different input counts. Thus these are operator
bounds on the whole band. To return to actual multiplication,
replace (\ref{red:grid}) on the source harmonic input or the
projected target harmonic input using the marked formula.
Replacing $\widetilde E$ by $E^0$ on either harmonic input
costs at most $O((b+1)^4\delta_b)$ times the $O(b+1)$ norm
of the expression if it follows the replacement. This proves
a one-exterior-step error $O((b+1)^5\delta_b+\lambda(t_*))$.
In particular it does not require a marked approximation
on an arbitrary nonharmonic image of a term.

\paragraph{Composition of the three steps.}
Apply the first exterior step, the movement in
(\ref{red:register}) on the extra data register, and the
other exterior step in reverse. The middle movement leaves
the exterior harmonic projections invariant. For the adjoint
mode begin at the other end. Inputs of total degree at most
$b-7$ suffice because the first exterior step can add one record
and a data wire, the movement can add one middle degree,
and the last exterior step returns an external wire.
There is spare capacity for temporarily inserting or
removing registers in each term.
Indeed, starting with exterior counts $i,j$ and middle degree
$d$, the first call gives $k+d\le i+j+d+2$ including the query.
After the middle step this is at most $b-4$. Even counting two extra
data wires temporarily leaves $k+d\le b-2$. The final native degree
is at most $b-4$. The target calculations use full multiplication
with spare output degrees. The bound on $k+d$ applies only at
the source of each comparison. Telescoping on the actual
multiplications intertwines $F_c$ with
$\rho^\dagger H_c\pi$, and their adjoints, to $O(e_b)$
on the stated bands.

\paragraph{Exact substitution on formal coefficients.}
At fixed $\rho,\pi$ change variables to
$G=\rho^\dagger H\pi$ by evaluating the coefficient in
$H$ at $\rho G\pi^\dagger$. This is a unitary change of
variables by Haar invariance, also when the coefficient
depends on the exterior samples. It takes $\rho^\dagger
H_c\pi$ to $G_c$ since both permutations are real. Use
the exterior lists and $\mathcal K$ as auxiliary
$\mathcal E$. This gives $J$. The formal degree does
not change.

To implement the substitution, recall that in the ordered-pair
convention of Lemma~\ref{lem:haar} a pair $(x,y)$
represents $H_{yx}$ in the positive bank. Substitution
$H=U G W$ acts by $W$ on $x$ and $U^\top$ on $y$,
with conjugated actions in the negative bank. Substitution
$H=G^\dagger$ exchanges fields and banks. The identities
are exact for monomial synthesis. These transformations
preserve symmetry and the kernel of opposite-bank Bell
tests. Their intertwining with the unitary on probability
space implies covariance of the Gram, hence also of its
positive inverse square root. Thus they are exact in
polar coordinates. Explicitly, let $T$ perform the field changes
on the harmonic array, $\mathcal L$ be monomial synthesis and
$\mathcal V$ be the unitary change of functions. Suppressing
the relabeling of banks, one has
$\mathcal L T=\mathcal V\mathcal L$. For the compressed Gram
$G_0=\mathcal L^\dagger\mathcal L$ on that array,
$T^\dagger G_0 T=G_0$. Functional calculus then gives
\[
   (\mathcal L G_0^{-1/2})T
        = \mathcal V(\mathcal L G_0^{-1/2}).
\]
For bank exchange this is read on the direct sum of the two
bidegrees. It also holds when the matrices determining $T$ depend
on the separate exterior samples, by integration of the identities
at fixed samples. This is the covariance used in
Section~\ref{sec:block}.

For $H=\rho G\pi^\dagger$ the field
actions use at most $2H_*$ exterior permutation calls,
with coherent padding. They increase the exterior degree
by at most $2H_*$. Replacing those calls by the ordinary
grids of Lemma~\ref{lem:grid} costs $O(H_*\lambda(t_*))$
on the harmonic comparison input. Use true unitary
suffixes on every error component. This proves the circuit
assertion without ever querying a formal Haar sample.
A fixed unitary factor can be absorbed by the same
translation with its signed variants taken consistently. In
particular if $F'=UFW$ at a fixed end, use the output variable
$G'=UGW$ by substituting $G=U^\dagger G' W^\dagger$ in the
coefficient. The substitution fixes vacuum and preserves every
formal degree. It sends each signed multiplication by $UGW$ to
the corresponding signed multiplication by $G'$ with the same
phase.
\end{proof}

For $h$ as in Theorem~\ref{thm:main}, Section~\ref{sec:finish}
establishes Definition~\ref{red:wire} with the same maps on all
smaller bands. The construction uses contractions and isometries
followed only by mathematical projections. Thus the map of
Lemma~\ref{red:triple} is a contraction, and
$e_b=\poly(b+1)/\sqrt N$. This proves Lemma~\ref{lem:expose}.

\begingroup
\small
\phantomsection

\endgroup

\end{document}